\documentclass[aps,prl,10pt,floatfix,twocolumn,superscriptaddress,longbibliography]{revtex4-2}

\usepackage{lmodern}\usepackage{graphicx,booktabs}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage[hypertexnames=false]{hyperref}

\definecolor{apsblue}{RGB}{24,58,108}

\hypersetup{
  colorlinks=true,
  linkcolor=apsblue,
  citecolor=apsblue,
  urlcolor=apsblue,
  pdftitle={Directional Exponential Decay, Continuity of the Typical Localization Length, and Spectral-Type Counting in the Three-Dimensional Anderson Model},
  pdfauthor={Jiaxu Wen}
}

\usepackage{adjustbox}
\newcommand{\mathscr}[1]{\mathcal{#1}}
\newtheorem{theorem}{Theorem}
\newcommand{\fitmath}[2]{\adjustbox{max width=\dimexpr\linewidth-#1pt\relax}{$\displaystyle #2$}}
\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother

\title{Directional Exponential Decay, Continuity of the Typical Localization Length,\texorpdfstring{\\}{ }and Spectral-Type Counting in the Three-Dimensional Anderson Model}
\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Provincial Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{Zenodo v1.5.0, 2 January 2027; first edition 25 December 2026}

\begin{abstract}
How does exponential decay fail at the boundary of dynamical localization, and what can a single finite-volume resolvent test certify about the infinite-volume localization length? For the three-dimensional Anderson model with independent uniform site energies at any positive disorder, we associate a spatial seminorm with every joint weak limit of the potential and the Green matrix at a prescribed energy. The seminorm controls logarithmic attenuation uniformly in both endpoints: it is a deterministic norm exactly in the region of strong dynamical localization, whereas elsewhere its kernel contains a plane and at Lebesgue-almost every such energy is all of space. The typical axial inverse localization length $a(\lambda,E)$ is jointly continuous in energy and disorder, vanishes on leaving the localized region, and is recovered by a median of three finite-box face measurements. At the band center $E=0$ with uniform disorder in a compact positive interval, a single finite-volume pass on a cube of radius $m$ over the inverse-volume height window $[m^{-3},2m^{-3}]$ implies strong Hilbert--Schmidt dynamical localization near zero and bounds the same typical rate by $a(\lambda,0)\ge c\log^2 m/m$ ($\xi=1/a\le C m/\log^2 m$), via source-free strip propagation, exact scalar Lagrange interpolation to the real axis, and real-wall resampling. For a one-parameter family of fourth-Legendre disorder shapes at $E=0$, we also calibrate polynomial versus exponential real-wall tests against $\xi$, show why matched crossing curves discard a common velocity, and formulate conditional necessary and sufficient tests for a critical exponent without assuming universality or a unique mobility edge. Finally, counting sites whose local spectral weight exceeds that at the origin, with the energy-width limit taken first, distinguishes the pure point, singular continuous, and absolutely continuous spectral projections almost surely.
\end{abstract}

\maketitle
\setcounter{secnumdepth}{2}

\section{Introduction, Model, and Main Results}

Consider the three-dimensional simple cubic Anderson operator $H_\lambda = -\mathcal{A} + \operatorname{diag}(V)$ on $\ell^2(\mathbb{Z}^3)$ with nearest-neighbor hopping $-1$ and i.i.d.\ potentials $V_x \sim \mathrm{Unif}[-\lambda,\lambda]$ at any fixed $\lambda > 0$. Inside the almost-sure spectrum $\Sigma_\lambda = [-6-\lambda, 6+\lambda]$, cancellations between positive and negative resolvent contributions prevent direct application of nonnegative-potential shape theorems such as Zerner~\cite{Zer98}, while at exceptional energies the real-axis Green matrix may lack a pointwise boundary value.

This paper develops a structural theory valid at \textbf{arbitrary positive disorder $\lambda > 0$}, using Herglotz boundary theory~\cite{GT97}, spectral averaging, and finite-volume localization criteria, together with a quantitative single-scale finite-volume pass at the band center. The four main results are:

Write SI for strong dynamical localization on a neighborhood (Sec.~II.1) and MT for its relative complement in the spectrum. We compare these sets using exponential attenuation, independently of the boundary of the closed absolutely continuous support. The almost-sure statements at fixed energy allow the exceptional sample set to depend on that energy. The eigenfunction conclusion uses a separate spectral disintegration.

\begin{theorem}[All-energy directional attenuation and phase boundary equality]\label{thm:p3-A}
Fix any $\lambda > 0$ and any $E \in [-6-\lambda, 6+\lambda]$. For every subsequential joint weak limit $(V, F)$ of $(V, (H_\lambda - E - i\eta)^{-1})$ as $\eta\downarrow 0$, there exists an almost-sure seminorm $m$ on $\mathbb{R}^3$ such that
\[
\max_{x,y\in[-R,R]^3\cap\mathbb{Z}^3}\bigl|\log|F_{xy}| + m(y-x)\bigr| = o(R).
\]
Moreover, $\dim\ker(m) = 0$ (with $m$ a deterministic norm and the ordinary boundary limit existing) if and only if $E \in \mathrm{SI}$; and $\dim\ker(m) \in \{2,3\}$ (with $\dim\ker(m)=3$ whenever the diagonal boundary limit exists finite a.s.) if and only if $E \in \mathrm{MT}$. Consequently, the degeneracy set of $m$ equals $\mathrm{MT}$ pointwise, and almost surely every eigenvalue of $H_\lambda$ is simple with everywhere-nonzero eigenfunction obeying $\log|\varphi_x/\varphi_0| = -\mu_E(x) + o(|x|_\infty)$ (deterministic norm on $\mathrm{SI}$, sublinear in every direction on $\mathrm{MT}$).
\end{theorem}

Let $D_L=[-L,L]^3\cap\mathbb Z^3$, $G_{D_L}(E)=(H_{D_L}-E)^{-1}$ with Dirichlet boundary conditions, and let $\partial_e D_L$ consist of outgoing nearest-neighbor bonds. The rate below uses the real finite-box inverse:
\[
\begin{gathered}
T_L(E;s)=\sum_{(u,v)\in\partial_e D_L}\mathbb E|G_{D_L}(0,u;E)|^s,\\
m_s(\lambda,E)=\lim_{L\to\infty}\frac{-\log T_L(E;s)}{L}.
\end{gathered}
\]
The logarithm follows the expectation. The subsequent small-$s$ limit identifies the typical axial rate on SI.

\begin{theorem}[Joint continuity of the typical localization rate]\label{thm:p3-B}
On $\mathcal{S} = \{(\lambda,E) : \lambda > 0,\ |E| \le 6+\lambda\}$, the limit $a(\lambda,E) = \lim_{s\downarrow 0} m_s(\lambda,E)/s = \sup_{0<s<1} m_s(\lambda,E)/s$ is finite and jointly continuous, strictly positive on $\mathrm{SI}$, and identically zero on $\mathrm{MT}$. In particular, the axial typical localization length $1/a(\lambda,E)$ diverges on every approach from $\mathrm{SI}$ to $\mathrm{MT}$.
\end{theorem}

\begin{theorem}[Single spatial count recovering all three spectral projections]\label{thm:p3-C}
At fixed $\lambda > 0$, almost surely for $V$, up to a single spectral null set, the ratios
\[
J_x(E) = \lim_{h\downarrow 0}
 \frac{\langle\delta_x, 1_{(E-h,E+h)}(H_\lambda)\delta_x\rangle}
      {\langle\delta_0, 1_{(E-h,E+h)}(H_\lambda)\delta_0\rangle} \in (0,\infty)
\]
exist simultaneously for all $x \in \mathbb{Z}^3$. Setting $N_b(R,E) = \#\{x\in D_R : J_x(E) > b\}$, simultaneously for all $b > 0$ (and with $b=1$ sufficient to define Borel sets $A_{\mathrm{pp}}, A_{\mathrm{sc}}, A_{\mathrm{ac}}$):
\begin{enumerate}
\item On $A_{\mathrm{pp}}$ (pure point): $N_b(R,E)$ is bounded as $R\to\infty$ and $N_b(R,E)/|D_R|\to 0$.
\item On $A_{\mathrm{sc}}$ (singular continuous): $N_b(R,E)\to\infty$ while $N_b(R,E)/|D_R|\to 0$.
\item On $A_{\mathrm{ac}}$ (absolutely continuous): $N_b(R,E)/|D_R|$ converges to a limit strictly in $(0,1)$.
\end{enumerate}
For every Borel set $B$, $1_{B\cap A_t}(H_\lambda) = 1_B(H_\lambda) P_t$ ($t\in\{\mathrm{pp},\mathrm{sc},\mathrm{ac}\}$). In particular, no nonzero continuous spectral component can have spatially bounded relative site weights.
\end{theorem}

The next theorem specializes strictly to the uniform site law $V_x\sim\mathrm{Unif}[-\lambda,\lambda]$ at the band center $E=0$, with $\lambda$ in a compact positive interval. Using the max norm $|x|_\infty$, natural logarithms, and Dirichlet boxes, let $D_m=\{|x|_\infty\le m\}$ (radius $m$, side length $2m+1$), inner core $I_m=D_{\lfloor m/8\rfloor}$ (written $D_{m/8}$), outer shell $O_m=D_m\setminus D_{\lfloor m/2\rfloor}$ (written $D_m\setminus D_{m/2}$), and
\[
 f_m(t)=\|1_{I_m}\,t(H_{D_m}-it)^{-1}1_{O_m}\|,\qquad P_{\mathrm{s}}=54^{-80^3}.
\]

\begin{theorem}[Single-scale inverse-volume pass at the band center]\label{thm:p3-D}
For the uniform site law on $[-\lambda,\lambda]$ with $\lambda$ in a compact positive interval and $E=0$, suppose that at one sufficiently large integer radius $m$,
\[
 \mathbb{P}\Bigl\{\sup_{m^{-3}\le t\le 2m^{-3}} f_m(t) > e^{-\log^2 m}\Bigr\} \le P_{\mathrm{s}}.
\]
Then $0\in\mathrm{SI}$ (zero has a neighborhood of strong Hilbert--Schmidt dynamical localization), and the typical axial decay rate of Theorem~\ref{thm:p3-B} and its inverse length satisfy
\[
\begin{gathered}
 a(\lambda,0)=\lim_{k\to\infty}-k^{-1}\mathbb{E}\log|G(0,ke_1)|\ge c\frac{\log^2 m}{m},\\
 \xi=\frac{1}{a(\lambda,0)}\le C\frac{m}{\log^2 m},
\end{gathered}
\]
with positive constants $c,C$ uniform on the compact disorder interval. In particular, a pass on $[m^{-b},1]$ suffices for every $b\ge 3$. At a common large starting size, both the first passing scale and the start of permanent passage are at least $c'\xi\log^2\xi$ for large finite $\xi$ (with a missing scale counted as $\infty$), without assuming monotonicity of the test in the box size.
\end{theorem}

The Simon--Wolff criterion distinguishes point mass from continuous mass through square summability~\cite{SW86}. A divergent sum by itself does not distinguish the two continuous spectral types. Theorem~\ref{thm:p3-C} distinguishes them by the frequency of returns above one fixed relative weight, complementing the spectral structure results of Jak\v{s}i\'c and Last~\cite{JL00}. For localization, the fractional-moment criteria of Refs.~\cite{AM93,ASFH00} motivate two complementary questions: what directional information remains when an exponential rate vanishes (Theorem~\ref{thm:p3-A}), and what quantitative localization length is forced by a single finite-volume resolvent pass at the inverse-volume energy scale (Theorem~\ref{thm:p3-D})?

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{assets/counting_figure.pdf}
\caption{Spectral classification by the limiting count of sites with relative weight above $b>0$. The energy-window width tends to zero before the cube radius $R$ grows. Entries summarize Theorem~\ref{thm:p3-C}; they are not finite-volume data.}
\label{fig:counting}
\end{figure}

\begin{table*}[t]
\centering
\caption{Summary of principal notation unifying directional decay, fractional-moment rates, and finite-box probes.}
\begin{tabular}{lp{0.73\textwidth}}
\toprule
Symbol & Meaning \\
\midrule
$m(\cdot)$ & Random (deterministic on $\mathrm{SI}$) directional attenuation seminorm of a weak limit $F$ (Sec.~III) \\
$m_s(\lambda,E)$ & Real-axis fractional-moment decay rate of order $s\in(0,1)$ (Sec.~IV) \\
$a(\lambda,E),\ \xi$ & Axial typical localization rate $\lim_{s\downarrow 0} m_s(\lambda,E)/s$ (equals $m(e_i)$ on $\mathrm{SI}$) and length $\xi=1/a$ \\
$J_x(E),\ N_b(R,E)$ & Local spectral measure ratio at site $x$ and exceedance count in $D_R$ (Theorem~\ref{thm:p3-C}) \\
$D_m, I_m, O_m, P_{\mathrm{s}}$ & Strip test box of radius $m$ (side $2m+1$), core $D_{m/8}$, shell $D_m\setminus D_{m/2}$, and threshold $P_{\mathrm{s}}=54^{-80^3}$ \\
$\Lambda_n, \chi_n, \Gamma_n, W_n$ & Real-wall box ($n\in 6\mathbb{N}$, radius $n/2-1$, side $n-1$), core $1_{\{|x|_\infty<n/6\}}$, wall $1_{\{|x|_\infty=n/2-1\}}$, norm $W_n=\|\Gamma_n H_{\Lambda_n}^{-1}\chi_n\|$ \\
$\rho_s, P_4$ & Band-center shape density $\frac{1}{2}(1+s P_4(x))1_{[-1,1]}(x)$ ($|s|\le 1/2$) with fourth Legendre polynomial $P_4(x)=(35x^4-30x^2+3)/8$ \\
\bottomrule
\end{tabular}
\end{table*}

\paragraph{What can be read from finite data?} For the axial rate at arbitrary $(\lambda,E)$, invert the Dirichlet operator on $D_{L^2}$ and use the opposite faces of the inner cube $[0,L]^3$. Take the largest real Green entry in modulus across each pair of faces, compute the positive part of its negative logarithm per unit length, and take the median over the three axes. Equation (CT3) proves convergence in every finite $L^p$, uniformly on compact parameter sets. At a fixed exceptional MT energy two face pairs suffice for this statistic even when the transparent plane is random. At the band center $E=0$ for the uniform law, Theorem~\ref{thm:p3-D} upgrades a single successful inverse-volume box test to dynamical localization and a direct upper bound $\xi\le Cm/\log^2 m$ on the same typical length. By contrast, for the spectral count the order of limits is reversed: first shrink the energy interval at each site, then grow the cube; a single finite count cannot classify a component.

The four theorems make distinct assumptions on energy and disorder. Theorems~\ref{thm:p3-A}--\ref{thm:p3-C} hold for the uniform site law at every $\lambda>0$ across the full spectrum: Theorem~\ref{thm:p3-A} fixes $E$ before drawing the potential (including exceptional energies), Theorem~\ref{thm:p3-B} extracts a continuous rate from real Dirichlet cubes, and Theorem~\ref{thm:p3-C} draws a realization first and samples energy from its spectral measure. Theorem~\ref{thm:p3-D} is restricted to the uniform law at $E=0$ with $\lambda$ in a compact positive interval; Section~V also examines real-wall calibration and shape comparisons for the fourth-Legendre family $\rho_s$ at $E=0$, keeping the two scopes and orders of limits explicit.

The difficult part of the shape estimate is the control of cancellations between distant entries. Section~\ref{sec:p3-shape} joins short segments in a balanced tree, obtains uniformity in both endpoints, and compares two limiting inverses in the same potential. Section~\ref{sec:p3-cont} connects this geometry with a measurable rate via the median of three opposite-face costs. Section~\ref{sec:p3-finite} proves Theorem~\ref{thm:p3-D} via strip propagation, exact scalar Lagrange interpolation, and real-wall resampling, and summarizes the resulting finite-box resolution, real-wall calibration, matching obstruction, and conditional exponent tests. Appendices~\ref{app:p3-basis} and~\ref{app:p3-returns} give the spectral disintegration and return argument. The supplement contains the two-copy cut and transmission bound (I), the local density law (II), the finite variational estimates (III), and the band-center real-wall calibration, strip propagation, and shape-comparison proofs (IV).
\setcounter{secnumdepth}{1}
\section{Proof Architecture and Spectral Disintegration}\label{sec:p3-arch}

\subsection{1. Model and conventions}

For each fixed \(\lambda>0\), independently sample \(V_x\) uniformly on \([-\lambda,\lambda]\) under \(P\), and set
\[
\begin{gathered}
H=-\mathcal A+\operatorname{diag} V,\quad
 (\mathcal A u)_x=\sum_{|y-x|_1=1}u_y,\\
G(z)=(H-z)^{-1},\quad (T_xV)_y=V_{x+y}.
\end{gathered}
\]
The lattice is \(\mathbb Z^3\), \(D_R=[-R,R]^3\cap\mathbb Z^3\). A finite restriction is Dirichlet unless specified. The almost sure spectrum is \(\Sigma_\lambda=[-6-\lambda,6+\lambda]\). The norm bound gives one inclusion. For the other use cut-off plane waves of the constant-potential operator on large cubes where all potentials approximate that constant. At each fixed size and tolerance, disjoint independent cubes realize the condition almost surely. Use countably many sizes, tolerances, frequencies and constants, then closedness.

A spectral energy belongs to SI if it has a neighborhood where every compact subinterval \(I\), every finite spatial set \(B\) and every \(p>0\) satisfy
\[
\mathbb E\sup_{t\in\mathbb R}
 \|(1+|X|_\infty)^{p/2}e^{-itH}1_I(H)1_B\|_{\rm HS}^2<\infty .
\]
Here \(X\) is position, \(1_B\) is the spatial projection, and \(1_I(H)\) the spectral projection. Set \({\rm MT}=\Sigma_\lambda\setminus{\rm SI}\). Use relative boundaries within the spectrum. Constants may depend on the fixed disorder and, where indicated, on the energy. Site measures are \(\mu_x^V(I)=\langle\delta_x,1_I(H)\delta_x\rangle\). A spectral null set means a Borel set of zero projection for the given realization. Notation for auxiliary matrices and constants is local to each proof.

\subsection{2. Proof of Theorem A}

The proof separates the probability laws. Appendix A obtains the distinguished-site change of measure. Subsection 3 reverses it by differentiation for finite measures. For the shape assertion, the same finite-block test (B7) works for ordinary inverses and for stationary weak limits. We use it once in Sec.~III.7.4. The cut estimates needed for the opposite implication and the lower probability bound are in Supplement I. Appendix B supplies the spatial averages.

\subsection{3. From spectral sampling back to individual samples}

We now justify the reversal used in the spectral classification. At typical energies with \(n(E)>0\), Appendix~\ref{app:p3-basis} gives the equivalence of the laws \(Q^x_E\) with \(Q=Q^0_E\) and the finite strictly positive derivatives \(J_x\). All formulas admit jointly measurable versions using positive heights tending to zero. Thus, on the joint space,
\[
P(dV)\mu_x^V(dE)=J_x(V,E)P(dV)\mu_0^V(dE).
\]
Integrate on arbitrary measurable sets of potentials and a countable determining family of energy intervals including the entire line. Uniqueness of the integrals as functions of \(V\) yields on one \(P\)-conull set
\begin{equation}
\mu_x^V(dE)=J_x(V,E)\,\mu_0^V(dE)\quad\text{for all }x .
\tag{S1}
\end{equation}
All site measures are therefore equivalent. In particular any \(\mu_0^V\)-null set has zero projection because that projection annihilates every site vector. These statements apply also to Borel sets chosen after seeing \(V\).

Differentiation of (S1) with respect to the finite measure \(\mu_0^V\) gives simultaneously at all sites, for \(\mu_0^V\)-almost every \(E\),
\begin{equation}
J_x(V,E)=\lim_{h\downarrow0}
 \frac{\mu_x^V((E-h,E+h))}{\mu_0^V((E-h,E+h))}.
\tag{S2}
\end{equation}
For a short proof, centered open intervals for which the average of \(|f|\) against a finite Borel measure \(\nu\) is greater than \(a>0\) cover the corresponding bad set. Cover each compact subset by finitely many such intervals. Discard redundant intervals until no one can be removed while covering that compact set. Overlap is then at most two, since among three with a common point one is contained in the union of the two extreme intervals (or one interval contains another). Thus the measure of the compact subset is at most \(2\|f\|_{L^1(\nu)}/a\). The bad set is measurable using rational radii by continuity from below. Regularity and approximation by continuous functions, using errors \(2^{-2j}\) and thresholds \(2^{-j}\) as in Appendix~\ref{app:p3-returns}, Sec.~7(a), yield differentiation on the support of \(\nu\). This proof covers singular measures and atoms.

\subsection{4. Proof of Theorem C}

Work first at a fixed typical energy with the probability law \(Q\). Appendix~\ref{app:p3-basis} identifies which part of the joint measure corresponds to each of the three fibrewise spectral components, including the graph of atoms.

\textbf{Pure point part.} By Appendix~\ref{app:p3-basis} \S\S 2--3, \(\sum_x J_x=D(E)=1/\mu_0^V(\{E\})\). Thus each positive threshold has only finitely many exceedances. Each eigenvalue is simple since the trace of its projection is \(\sum_x\mu_x^V(\{E\})=1\) by (S1). Every normalized eigenvector \(\varphi\) has all coordinates nonzero and satisfies \(J_x=|\varphi_x/\varphi_0|^2\).

\textbf{Singular continuous part.} The sum is infinite. The metric constructed from the solution and the distances of individual potentials to the support endpoints has finite bounded balls by Appendix~\ref{app:p3-returns}, including the simultaneous small-ratio estimate (D2). The finite-volume coordinate change in Appendix~\ref{app:p3-returns} identifies null sets for local modifications. With these two results Appendix~\ref{app:p3-returns}, Sec.~6(d) proves infinitely many visits by \(|\psi_y|\) to each open positive interval, even with a specified finite local test already present at the origin. Use the trivial test and square the amplitudes. Consequently \(J_y\) has infinitely many visits to every open interval in \((0,\infty)\) and infinitely many exceedances of every threshold. Appendix~\ref{app:p3-returns}, Secs.~7(b)--7(c) show that all these exceedance frequencies are zero and give the fractional moment limit. These proofs also give the moment limit on the pure point branch.

\textbf{Absolutely continuous part.} The positive branch of Appendix~\ref{app:p3-basis} has \(Y_x=\Im G_{xx}(E+i0)>0\) and \(J_x=Y_x/Y_0\). Supplement~II \S\S 3--5 show that the law of \(Y_0\) under \(P\) has a density with strictly positive essential lower bound on every compact positive interval. That proof includes a uniform-in-exterior resonance estimate. The ergodic theorem in Appendix~\ref{app:p3-returns} yields the empirical limit under \(P\), hence also under \(Q\ll P\). For the realized sample the limit law is that of \(Y_0(\widetilde V,E)/Y_0(V,E)\) where \(\widetilde V\) is integrated against the original \(P\) and the denominator is held fixed. No independence of different sites is used. Its absence of atoms lets one use all positive thresholds at once. The limiting density of exceedances is strictly between zero and one for every threshold. The limits of all spatial moments of order \(0<p\le1\) follow from Appendix~\ref{app:p3-returns}, Sec.~7(c).

Integrate these arguments with \(n(E)dE\) and reverse the order using \S 3. Every claim holds for almost every potential and, in that potential, up to a single spectral null set. Thresholds and open intervals may be handled first with rational endpoints. The limiting distribution is continuous on the positive axis on all branches. Fractional powers use the common tail estimates in Appendix~\ref{app:p3-returns}. Every atom is included, since a spectral null set contains no eigenvalue. The exceptional energies of the shape theorem and the null sets in spectral disintegration are handled separately. For the fixed-energy shape assertion there is no discarded energy.

\subsection{5. The projections and the eigenfunction consequence}

On the set where the ratios exist and are finite positive at every site, define three Borel sets by the single threshold \(1\) in Sec.~I. Use open intervals in (S2), which can be tested with rational radii by approximating arbitrary radii from below. The sets defined using the limits of the counts are also Borel. All uncovered energies form a spectral null set by \S 4. Restricting \(\mu_0^V\) to the three sets gives its pure point, singular continuous and absolutely continuous pieces. By (S1) the same is true for every site. For each spectral type \(t\), its canonical projection \(P_t\) commutes with spectral projections and has the corresponding diagonal component measures. Hence for each site the squared norm of \((1_{A_t}(H)-P_t)\delta_x\) is zero, by adding the mass of the two mismatched components. Equality on a basis gives equality of projections. Multiplying by \(1_B(H)\) proves the assertion simultaneously for all Borel \(B\).

Finally, at every eigenvalue of almost every sample Section~\ref{sec:p3-shape} \S 6 and (S1) give
\[
\log |\varphi_x/\varphi_0|=-\mu_E(x)+o(|x|_\infty).
\]
Indeed the spectral sampling of any atom uses the off-root law in (A5), so (U2) transfers to the joint law and hence to all atoms. The deterministic function \(\mu_E\) on the ordinary eligible set may be chosen measurably by taking the limits along each integer direction in the ordinary law, for example through expectations of bounded continuous transforms of the normalized costs. The shape is a norm on SI and zero on MT. Thus even one escaping subsequence with strictly negative lower limit of the normalized logarithm places an eigenvalue in SI. The argument allows a pure point part in MT with slower decay. No general claim about arbitrary solutions of the difference equation is needed.
\section{Directional Exponential Attenuation and All-Energy Phase Equality}\label{sec:p3-shape}

\subsection{1. Results and quantifiers}

On \(\ell^2(\mathbb Z^3)\) let \(H=-\mathcal A+\operatorname{diag}V\) with nearest-neighbor adjacency and independent uniforms \(V_x\in[-\lambda,\lambda]\). Fix \(\lambda>0\). Use SI in the sense of strong Hilbert--Schmidt dynamical localization on an energy neighborhood as in Supplement~I, and MT for its complement within the almost sure spectrum. Write \(G(z)=(H-z)^{-1}\).

Call a fixed spectral energy \(E\) \textbf{eligible} if \(G_{00}(E+i\eta)\) has an almost surely finite complex limit as \(\eta\downarrow0\). This includes every energy with the full and finite-deletion boundary values in Appendix~\ref{app:p3-basis}. Eligibility holds for Lebesgue-almost every energy by the scalar Herglotz boundary theorem and Fubini, as in Appendix~\ref{app:p3-basis}. We prove below that \textbf{every SI energy} is eligible with real boundary values. On MT we impose only this diagonal limit for the shape assertion. We do not assert its existence at every exceptional MT energy. Probability-one events can depend on both \(\lambda\) and the specified energy.

For every eligible energy the following conclusions hold.

\textbf{Uniform spatial shape.} Let \(G_{xy}=G_{xy}(E+i0)\) be the full-space entrywise upper boundary values in the ordinary product ensemble. There is a deterministic cubic-symmetric seminorm \(\mu_E\) on \(\mathbb R^3\) such that almost surely
\begin{equation}
\begin{gathered}
\lim_{R\to\infty}\frac1R\max_{x,y\in D_R}
       \left|\log|G_{xy}|+\mu_E(y-x)\right|=0,\\
D_R=[-R,R]^3\cap\mathbb Z^3.
\end{gathered}
\tag{U1}
\end{equation}
It is a norm on SI and is identically zero on MT. In particular at every eligible MT energy there is simultaneous two-sided subexponential control of \textbf{all} the entries in the growing cube. No boundary sample is taken at a variable energy. The convergence is for fixed energy after the boundary limit.

\textbf{Spectral solutions.} At an eligible real-branch energy where the off-root law (A5) of Appendix~\ref{app:p3-basis} is defined, let \(Q=Q_E^0\) and \(\psi_0=1\) be the spectral law and normalized solution of Appendix~\ref{app:p3-basis} and Appendix~\ref{app:p3-returns}. Almost surely under \(Q\),
\begin{equation}
\log |\psi_x|=-\mu_E(x)+o(|x|_1)\qquad (|x|_1\to\infty)
\tag{U2}
\end{equation}
uniformly over sites. In particular, on the singular continuous branch,
\[
e^{-\epsilon |x|_1}\le |\psi_x|\le e^{\epsilon |x|_1}
 \quad\text{eventually for every }\epsilon>0 .
\]
This holds also for a hypothetical pure point component in MT. Any strictly positive exponential suppression along even one escaping subsequence, in the sense of a negative lower limit of \(|x|_1^{-1}\log|\psi_x|\), forces the energy to lie in SI on the indicated probability-one event.

\subsection{2. Existence, deletions and nonvanishing}

\subsubsection{2.1. From SI to a real boundary at each specified energy}

Fix any \(E\) in SI. We give the argument separately to avoid discarding a null set of energies on this branch. For \(0<\eta\le1\) and every \(b>0\), SI implies
\begin{equation}
\mathbb E |G_{uv}(E+i\eta)|\le C_b\eta^{-1}(1+|u-v|_\infty)^{-b}.
\tag{U3}
\end{equation}
Indeed choose a smooth energy cutoff equal to one near \(E\) and supported in a compact interval of the localization neighborhood, using its spectral intersection at an endpoint. Fourier inversion of the cutoff with an integrable Fourier transform bounds the time supremum of a cutoff propagation entry by a constant times the supremum with the interval projection. The defining Hilbert--Schmidt moment with exponent \(2b\), translation invariance and Cauchy--Schwarz bound the latter in expectation by \(C_b(1+|u-v|_\infty)^{-b}\). Integrating the damped propagator on positive times gives the factor \(\eta^{-1}\). For the complementary term the spectral multiplier has bounded derivatives of every fixed order uniformly in \(\eta\) on a compact interval containing the spectrum. Compose with a cosine parametrization of this interval and truncate the even Fourier series at degree strictly below \(|u-v|_1\) when the sites differ. Integration by parts gives faster than any power approximation in supremum norm. The resulting polynomial in \(H\) has zero entry between these sites by finite hopping range. This proves (U3).

For any fixed \(0<q<1\), \(0<\delta<1\), \(p>0\), the real finite-box inverse satisfies the following estimate:
\begin{equation}
\begin{gathered}
\mathbb E |G^{D_L}_{uv}(E)|^q\le C_{q,\delta,p}L^{-p}\\
(|u|_\infty\le(1-\delta)L,\ |u-v|_\infty\ge\delta L).
\end{gathered}
\tag{U3a}
\end{equation}
To verify this, use the geometric resolvent identity at the cut of \(D_L\) with a full-space factor on the \(u\) side. Each of the \(O(L^2)\) additional terms has expected absolute value at most \(C_{b,\delta}\eta^{-2}L^{-b}\) by (U3) and the deterministic finite resolvent norm bound. Set \(\eta=L^{-A}\). Except on an event of probability at most \(C_\lambda L^{3-B}\), the finite spectrum is at distance at least \(L^{-B}\) from \(E\), by single-site spectral averaging and summation over sites. On that good event removing \(i\eta\) costs at most \(L^{2B-A}\) in norm. On the exception use H\"older's inequality with the uniform entry moment bound at any order \(q'\in(q,1)\) from Supplement~I (2). The expectation of the \(q\)-th power is thus bounded by
\[
C_{b,\delta} (L^{2A+2-b})^q + L^{q(2B-A)}
                  + C_{q',\lambda} (C_\lambda L^{3-B})^{1-q/q'} .
\]
Choosing \(B\), then \(A\), then \(b\) sufficiently large proves (U3a).

Fix \(0<s<1\). By (U3a) choose a fixed large Dirichlet cut so that in Supplement~I (4) the first factor, multiplied by its constant and the size of the double boundary, is less than \(1/4\). Since this one box is fixed, almost sure continuity of its entries and uniform integrability of the \(s\)-moments by Supplement~I (2) keep the product below \(1/2\) at all sufficiently small positive heights. Iterate the translated Dirichlet version of Supplement~I (4) in full space, bounding its second sum by the number of sites times the largest term. Each step moves the starting point by at most the fixed radius plus one. At the last step use the uniform bound (2) of Supplement~I. This yields constants \(C,c,\eta_0>0\) such that
\begin{equation}
\sup_{0<\eta\le\eta_0}\mathbb E|G_{xy}(E+i\eta)|^s\le C e^{-c|x-y|_\infty}.
\tag{U3b}
\end{equation}

In particular
\[
\mathbb E\|G(E+i\eta)\delta_x\|_2^s
 \le\sum_y\mathbb E|G_{yx}(E+i\eta)|^s\le C'
\]
uniformly at small heights. The squared norm equals the integral of \(((t-E)^2+\eta^2)^{-1}\) against the spectral measure at \(x\). Monotone convergence gives finiteness of the integral of \(|t-E|^{-2}\) almost surely. The spectral theorem and dominated convergence now give convergence of each column in \(\ell^2\) to the inverse multiplier \((t-E)^{-1}\) applied to \(\delta_x\). The columns are real in the site basis in the limit, since the limiting multiplier is real and the operator is real. A countable intersection proves the claimed boundary assertion at this fixed SI energy.

\subsubsection{2.2. A single diagonal limit suffices}

Fix any eligible \(E\). Translation invariance and countability give all diagonal limits. For two distinct sites replace \(V_y\) by an independent copy, with nonzero difference \(d\) almost surely, and denote the new resolvent by \(G'\). The rank-one identity gives at positive heights
\[
G_{xy}(z)^2=(G_{xx}(z)-G'_{xx}(z))(1+dG_{yy}(z))/d .
\]
Here transpose symmetry is used. The right side has a finite limit almost surely in the enlarged product space. Hence the square on the left converges for almost every original sample. A continuous complex function of positive height whose square tends to a nonzero number must eventually remain in just one of the two disjoint neighborhoods of its square roots. If the square tends to zero the function tends to zero. This proves all entrywise limits without any prior nonvanishing assumption.

For any finite site set \(A\), the inverse of the compression \(G_{AA}(z)\) is the Schur matrix
\[
H_{AA}-zI-H_{A,A^c}G^{(A)}(z)H_{A^c,A}
\]
at positive height, with \(G^{(A)}\) the resolvent on the graph deleting \(A\). Its norm has bounded fractional moments uniformly in small positive height, for this fixed set, by Supplement~I (2) on the deleted system and finite range. If the limiting compression were singular, the inverse norms would diverge. Fatou's lemma therefore excludes singularity almost surely. The usual deletion formula
\[
G^{(A)}_{ij}=G_{ij}-G_{iA}G_{AA}^{-1}G_{Aj}
\]
passes entrywise to the boundary. Repeating the same inverse-norm argument in each deleted graph gives all required nonzero principal minors there. All conclusions hold simultaneously over finite deletions by countability. Fractional entry moments at the boundary are bounded uniformly in sites and deletions by Supplement~I (2) and Fatou's lemma.

In the full graph and after any finite deletion, every nearest-neighbor boundary entry has a uniformly bounded inverse absolute moment of some positive order. Here is a direct verification. Eliminate the complement of the pair \(x,y\) to write its effective matrix as
\[
M=\begin{pmatrix}V_x-a&-1-c\\-1-c&V_y-b\end{pmatrix}.
\]
All entries have bounded fractional moments of every order below one because the corrections involve only boundedly many deleted entries. In particular \(\det M\) has a fractional moment of some positive order. For \(1+c\), retain the neighbor layer \(W\) in the graph under consideration, excluding the pair. Then \(1+c=1+f^T K^{-1}g\) where \(K=A+\operatorname{diag}V_W\), and \(A\) involves only the further deleted resolvent and fixed terms. The numerator \(\det K+f^T\operatorname{adj}(K)g\) has full monomial coefficient one. Its inverse absolute moments of every order below one are uniformly bounded by successive affine integration in \(V_W\). If the layer is empty the numerator and denominator are both one. The denominator \(\det K\) has a bounded moment of some positive order by the fixed size and the entry bounds. H\"older's inequality then gives a uniform inverse moment of \(|1+c|\) of some positive order. Since \(G_{xy}=(1+c)/\det M\), another application of H\"older gives the asserted bound. Also \(G_{xx}^{-1}\) has uniform fractional moments by deleting \(x\). This argument uses no self-adjointness of a real-axis limit at energies carrying absolutely continuous spectrum.

All other off-diagonal entries between sites of the same connected component are nonzero almost surely by induction on graph distance. Take an intermediate site \(j\) of a shortest path. For almost every choice of all variables except \(V_j\), the two shorter entries are nonzero for almost every \(V_j\) by induction and Fubini. The entry between the endpoints is rational in \(V_j\) by the one-site Schur formula, with derivative minus the product of the two shorter entries by the rank-one identity. It cannot vanish identically and hence has only finitely many real zeros off its poles. Absolute continuity of the single-site law gives the induction step. Entries between disconnected components of a deletion are of course identically zero. In the full lattice every pair is connected.

\subsubsection{2.3. A triangle inequality with controlled errors}

Use \(\log^\pm a=[\pm\log a]_+\). Set \(U(x,y)=[-\log|G_{xy}|]_+\) for distinct sites and \(U(x,x)=0\). For distinct \(x,j,y\),
\begin{equation}
\begin{gathered}
U(x,y)\le U(x,j)+U(j,y)+D(x,j,y),\\
D(x,j,y)=\log^+\frac{|G_{xj}G_{jy}|}{|G_{xy}|}.
\end{gathered}
\tag{U4}
\end{equation}
Condition on all potentials except \(V_j=t\). The real-variable function \(G_{xy}(t)\) is a quotient of affine polynomials by Schur inversion. Its logarithmic derivative is \(-G_{xj}G_{jy}/G_{xy}\), by the rank-one identity. This is an identity of complex rational functions, used only off their poles and zeros. Each nonconstant affine factor contributes the reciprocal of the distance to a possibly complex root in absolute value. Consequently
\[
\mathbb P\{D(x,j,y)>u\}\le C_\lambda e^{-u}\qquad(u\ge0)
\]
uniformly in the triple. Define a stationary nonnegative field \(W_j\) as the positive part of the supremum of
\[
D(x,j,y)-10\log(2+|x-j|_1+|y-j|_1)
\]
over the two other sites. The polynomial count of pairs gives \(\mathbb P(W_j>u)\le C e^{-u}\). Inequality (U4) therefore holds with the last term replaced by \(W_j+10\log(2+|x-j|_1+|y-j|_1)\). This version also holds for repeated sites since the left side is zero or already a term on the right.

\subsection{3. Joining blocks without accumulating a logarithmic loss}

For any chain \(z_0,\ldots,z_k\) with positive integer step lengths \(l_i=|z_i-z_{i-1}|_1\) and \(N=\sum_i l_i\),
\begin{equation}
\begin{gathered}
U(z_0,z_k)\le \sum_{i=1}^k U(z_{i-1},z_i)\\
+\sum_{i=1}^{k-1} W_{z_i}
      +C k(1+\log(1+N/k)).
\end{gathered}
\tag{U5}
\end{equation}
To see this, recursively split a list of steps at its middle \textbf{by number of steps}. Each separating vertex is used once as a join. At depth \(a\) there are at most \(2^a\) intervals, and their total lengths are at most \(N\). Concavity bounds the sum of logarithmic errors there by \(C2^a\log(2+N/2^a)\), including empty slots. Sum up to \(\lceil\log_2 k\rceil\). The geometric weights and their first moments give (U5).

We shall use a uniform large-scale continuity consequence. Put
\[
W'_j=1+W_j+\sum_{v\sim j} U(j,v).
\]
It is stationary with every finite moment by the nearest-neighbor estimate of \S 2.2 and the exponential tail in \S 2.3. Let \(\rho(x,y)\) be the path metric with edge lengths \(W'_u+W'_v\). Applying (U5) to unit steps gives \(U(x,y)\le C\rho(x,y)\). For each fixed \(p>3\), almost surely for all sufficiently large \(R\),
\begin{equation}
U(x,y)\le C_p R^{3/p}|x-y|_\infty^{1-3/p}
                   \qquad (x,y\in D_R).
\tag{U6}
\end{equation}
For a proof apply the discrete cube Poincar\'e estimate to \(f(v)=\rho(x,v)\). On a cube of radius \(r\ge1\), the mean absolute deviation from the cube average is bounded by \(Cr\) times the mean of \(W'\) on that cube. Indeed average the pair differences along paths changing the three coordinates in fixed order. Any edge occurs in at most \(C r^4\) ordered-pair paths and there are order \(r^6\) pairs. By H\"older this gives a bound \(C_p r^{1-3/p}(\sum_{D_{10R}}(W'_v)^p)^{1/p}\) in the cubes needed below. Telescope averages over dyadic radii from one up to the first power of two at least \(|x-y|_\infty\), once at each endpoint. Successive averages differ by at most the displayed bound times a fixed volume ratio, including the singleton at the start. Compare the last averages in one cube of twice the final radius. Summation is geometric since \(p>3\). The ergodic theorem for iid lattice translations applied to the stationary integrable function \((W'_0)^p\) bounds the final sum of powers by \(C R^3\), proving (U6).

The exponential tail also gives \(\max_{j\in D_R} W_j=O(\log R)\) almost surely. Using (U4) in both directions, changing one endpoint of \(U\) inside \(D_R\) changes the answer by at most (U6) for the pair of changed sites plus \(O(\log R)\), uniformly. This is the only uniform modulus needed below.

\subsection{4. A deterministic directional limit}

Fix \(v\in\mathbb Z^3\setminus\{0\}\) and put \(a=\liminf_{n\to\infty}U(0,nv)/n\). It is finite by (U6). By the endpoint modulus, shifting both endpoints by \(v\) leaves the liminf unchanged. Translation by \(v\) acts ergodically on the iid ensemble, so \(a\) is deterministic.

Fix \(\delta>0\) and integers \(1\le K\le M\). Call a site \(jv\) good if there is a length \(k\in[K,M]\) such that
\[
U(jv,(j+k)v)\le(a+\delta) k .
\]
For each fixed \(K\) the probability of a bad site tends to zero as \(M\to\infty\), by the definition of \(a\). Starting at 0, use any first admissible length at a good site and a unit step in the \(v\) direction at a bad site, until less than \(M\) indices remain. Complete by unit steps. The total number of pieces \(k_n\) is at most \(n/K\) plus the number of bad indices in \([0,n)\) plus \(M\). The cost of the good pieces is at most \((a+\delta)n\). The bad costs are at most the sum over all bad indices of \(U(jv,(j+1)v)\). The last fixed number of terms divided by \(n\) tends to zero by stationarity and integrability, using the first Borel--Cantelli lemma. For the join costs in (U5), for every \(T>0\) use
\[
\sum_{\rm joins} W_{jv}\le T k_n+\sum_{j=0}^{n-1} W_{jv}\mathbf1_{W_{jv}>T}.
\]
All deterministic-index averages have their ergodic limits. In (U5) use total length \(n|v|_1\). First take the upper limit in \(n\), then let \(M\to\infty\) for fixed \(K\). The bad-site cost per index tends to zero by dominated convergence, since \(U(0,v)\) is integrable by (U5) along unit steps. The result is
\[
\begin{gathered}
\limsup_n U(0,nv)/n\le
 a+\delta+T/K\\
+\mathbb E[W_0\mathbf1_{W_0>T}]
      +\frac C K(1+\log(1+K|v|_1)).
\end{gathered}
\]
Now send \(K\), then \(T\), to infinity, then \(\delta\) to zero. Countably many choices suffice. We have proved convergence to a deterministic \(\mu(v)\) for every integer vector simultaneously.

The function is integer homogeneous, symmetric and invariant under signed coordinate permutations by the limits and the law. For \(u,v\in\mathbb Z^3\) use (U4) at \(0,nu,n(u+v)\) and divide by \(n\). The translated term \(U(nu,n(u+v))/n\) converges in probability to \(\mu(v)\) by stationarity. The error vanishes in probability. Thus \(\mu(u+v)\le\mu(u)+\mu(v)\). Rational extension and the bound by the sum of the coordinate costs give a continuous seminorm on \(\mathbb R^3\). If it vanishes at a nonzero vector, reflecting just one nonzero coordinate and subtracting gives a nonzero coordinate vector in its kernel. Cubic symmetry then makes the seminorm identically zero.

\subsection{5. Uniformity in both endpoints and the phase identification}

Approximate \(D_R/R\) by a fixed finite rational net, using integer multiples of fixed lattice vectors to approximate the scaled net points to within bounded lattice error. Directional convergence and (U6) with the endpoint modulus give
\[
\max_{y\in D_R}|U(0,y)-\mu(y)|=o(R)
\]
almost surely, by taking a countable sequence of finer nets. To free the first endpoint, fix \(\epsilon,\delta>0\) small. Call a site \(x\) regular if \(|U(x,y)-\mu(y-x)|\le\epsilon |y-x|_\infty\) whenever \(|x-y|_\infty\ge K\). The probability of irregularity tends to zero with \(K\). Choose \(K\) so large that the ergodic count of irregular sites in \(D_{2R}\) is eventually smaller than the volume of a cube of radius \(\lfloor\delta R\rfloor\). Every \(x\in D_R\) is then within \(\delta R\) of a regular point. Move the first endpoint to that point using the modulus in \S 3 and continuity of \(\mu\). At separations below \(K\) use (U6) directly. Sending \(\epsilon,\delta\to0\) gives the claimed uniform convergence for \(U\). Uniform upper bounds on the fractional moments of all entries and the diagonal inverse bound of \S 2 show by union bounds and Borel--Cantelli that \(\max_{x,y\in D_R}\log^+|G_{xy}|\) and \(\max_{x\in D_R}\log^-|G_{xx}|\) are \(O(\log R)\) almost surely. This proves (U1).

The norm implication follows from the finite-block argument of Sec.~III.7.4 applied to the ordinary boundary law. For the converse, (U3b) and Fatou give an exponentially decaying fractional moment. Markov's inequality and summation over sites then force strictly positive directional cost. Thus on SI the shape is a norm; at any eligible MT energy cubic symmetry makes it zero.

\subsection{6. Transfer to the spectral solution}

At a real-branch energy where (A5) of Appendix~\ref{app:p3-basis} defines the spectral law with positive finite normalizing density, the ordinary ratios \(G_{0x}/G_{00}\) are independent of the root potential by Schur elimination. They equal the off-root solution of Appendix~\ref{app:p3-returns}, with the origin normalized to one. Apply (U1) to these ratios in the ordinary product ensemble. This gives an event depending only on the off-root potentials, of full off-root product probability. Formula (A5) of Appendix~\ref{app:p3-basis} transfers that event to \(Q\) by absolute continuity on the off-root variables. This proves (U2) without taking a full inverse at the tuned sample.

If \(\mu_E\) is a norm, it has a positive minimum on the unit sphere. Equation (U2) then gives exponential decay and square summability. On the singular continuous component this is impossible by the spectral disintegration in Appendix~\ref{app:p3-basis}. The zero seminorm on MT gives the two-sided subexponential bounds at every eligible real-branch energy for which this spectral law is defined. The spectral formulation uses the disintegration on its stated domain, without prescribing the value of an arbitrary version of a conditional distribution at a null energy.
\subsection{7. All-Energy Weak Limits and Exclusion of One-Dimensional Kernels}

\subsubsection{7.1. Question and statement}

For fixed \(\lambda>0\) and deterministic \(E\in\Sigma_\lambda\), let \(\mathscr L_E\) be all joint weak limit laws of
\[
\fitmath{0}{(V,G(E+i\eta)) \qquad \text{along deterministic sequences }\eta\downarrow0 .}
\]
Use entrywise coordinates on the countable product. Write \((V,F)\) for a realization of such a law. There is no boundary-value assumption here. Does exponential attenuation distinguish the two dynamical regions even when the limit law may depend on the sequence?

\textbf{Theorem A.} The set \(\mathscr L_E\) is nonempty. For every law in it there is almost surely a translation-invariant, possibly random seminorm \(m\) on \(\mathbb R^3\) satisfying
\begin{equation}
\frac1R\max_{x,y\in D_R}
     \left|\log|F_{xy}|+m(y-x)\right|\ \longrightarrow\ 0 .
\tag{W1}
\end{equation}
Its rank means \(3-\dim\ker m\). The following alternatives hold at \textbf{every} specified spectral energy.

\begin{itemize}
\item On SI the limit law is unique. Its shape is a deterministic cubic-symmetric norm of rank three.
\item On MT, under \textbf{every} limiting law, the rank is at most one almost surely. A whole plane of displacement directions simultaneously has zero exponential cost. At any MT energy with an almost surely finite diagonal boundary value the rank is zero, with the unique limit given by the ordinary boundary matrix. This includes Lebesgue-almost every MT energy.
\end{itemize}

In particular the set where the exponential shape is degenerate coincides pointwise with MT, and so do the relative boundaries. Rank two never occurs. Whether rank one occurs where there is no ordinary diagonal limit is open here. The rank test and plane conclusion require no decision on that finer question.

\subsubsection{7.2. Existence and integrability}

The bounds (2) of Supplement~I make every entry tight uniformly for \(0<\eta\le1\). Taking compact disks for individual entries with summable error probabilities gives tightness in the countable product. Sequential compactness of tight probabilities on a Polish space gives the assertion. The potential marginal is the original iid law \(P\). The joint law is stationary and invariant under cubic symmetries. Since the lattice equations involve finite sums, in the limit
\begin{equation}
F^{\mathsf T}=F,\qquad (H_V-E)F=F(H_V-E)=I
\tag{W2}
\end{equation}
entry by entry. No bounded operator property of \(F\) is presumed.

Before taking a limit the inverse moment proofs for neighbors and diagonals in Section~\ref{sec:p3-shape} \S 2.2 work at \(E+i\eta\) with \(0<\eta\le1\). All layer sizes there are bounded, all deleted-entry moments are uniform, the full monomial still has coefficient one, and the affine estimate in Appendix~\ref{app:p3-basis} \S 4 permits complex coefficients. Thus both logarithmic tails for neighbors and diagonals are exponentially bounded uniformly in height. The positive logarithm has this property for every pair by (2) of Supplement~I. At positive heights all full entries are nonzero almost surely by the shortest-path induction in Section~\ref{sec:p3-shape} \S 2.2.

At positive height the logarithmic derivative in Section~\ref{sec:p3-shape} \S 2.3 gives for each distinct triple
\[
\Pr\{|G_{xj}G_{jy}|>e^u|G_{xy}|\}\le C e^{-u},\qquad u\ge0 .
\]
This event is open in the three complex entries. The bound passes by the open-set inequality for weak convergence, as do the tail bounds above. Letting \(u\to\infty\) and using induction along shortest paths therefore excludes zero entries of \(F\). The variables \(U,W,W'\) of Section~\ref{sec:p3-shape} \S\S 2--3, defined from \(F\), have the same triangle estimate, join bound (U5), and moment bounds used there. This needs no conditional law of \(V_j\) given the limiting field.

\subsubsection{7.3. Shape without ergodicity}

Here are the modifications to Section~\ref{sec:p3-shape} \S\S 3--5. Appendix~\ref{app:p3-returns} proves the pointwise ergodic facts. Write \(\mathcal I\) for the sigma field of invariants of the full action, and \(\mathcal I_v\) for that of translation by \(v\ne0\).

The cube average of \((W'_0)^p\) in (U6) now converges to a finite conditional expectation given \(\mathcal I\). The constant is sample dependent and finite. The bound \(\max_{j\in D_R} W_j=O(\log R)\) still holds by summation of tail bounds. The endpoint modulus gives an \(o(n)\) change on shifting both endpoints by any fixed lattice vector at distances of order \(n\).

For each nonzero integer \(v\), the finite nonnegative quantity
\[
a_v=\liminf_n U(0,nv)/n
\]
is therefore invariant under \textbf{all} translations. In Section~\ref{sec:p3-shape} \S 4 call a site good using the threshold \(a_v+\delta\) of that sample. Its invariance makes the indicator stationary. Use the one-sided ergodic theorem along \(v\) with conditional expectation given \(\mathcal I_v\). At fixed \(K\), as \(M\) increases the bad-site indicator decreases to zero almost surely, as does its product with the integrable cost \(U(0,v)\). Conditional dominated convergence makes both limiting bad-site averages tend to zero. The join tail is now \(\mathbb E[W_0 1_{\{W_0>T\}}\mid\mathcal I_v]\), vanishing almost surely as \(T\to\infty\). The final \(M\) costs still give a negligible fraction by stationarity and integrability. The same countable limits as in Section~\ref{sec:p3-shape} give an actual limit \(a_v\).

Transpose symmetry and translation invariance in law give \(a_{-v}=a_v\) almost surely. Indeed \(U(0,-nv)/n\) equals \(U(0,nv)/n\) on the sample translated by \(-nv\), and \(a_v\) is invariant. Its error relative to \(a_v\) tends to zero in probability. The triangle comparison with the translated term at \(nu\) works identically. Integer homogeneity follows by subsequences. Thus \(m(v)=a_v\) extends to a continuous random seminorm by the triangle inequality and the coordinate bound. It is invariant under shifts on a common conull set. Its distribution respects cubic symmetries. We need no such assumption on individual realizations.

The finite-net proof of uniformity from 0 works unchanged. For the two-endpoint version the irregular-site frequencies in Section~\ref{sec:p3-shape} \S 5 converge to conditional probabilities given \(\mathcal I\). These decrease to zero almost surely as \(K\to\infty\). Take the common set of convergence for all integers \(K\) first. One may now choose a sufficiently large \(K\) for each sample. All constants in the endpoint modulus are fixed for that sample. Taking countably many mesh sizes and tolerances proves (W1), including the logarithms of the diagonal entries by their two tail bounds.

\subsubsection{7.4. A norm component forces SI}

After conditioning on any invariant event of positive probability in the limiting law, the potential marginal is still \(P\). Indeed it is invariant and absolutely continuous with respect to the ergodic iid law. Its density is invariant and hence constant.

Suppose $m$ is a norm with positive probability. Condition on the invariant event that $m(v)\ge c|v|_\infty$ for every $v$, choosing some deterministic $c>0$ for which this event has positive probability. The potential marginal remains iid. Put $D=D_{2R}$ and $X_R=\{0\}\times[-R,R]^2$ on the lattice. By (W1), between $X_R$ and either endpoint of any bond crossing $D$ the entries of $F$ are eventually bounded by $e^{-cR/2}$ almost surely. For $G_D=(H_D-E)^{-1}$, restriction of (W2) gives
\[
 (G_D)_{D,X_R}=F_{D,X_R}
   +G_D H_{D,D^c} F_{D^c,X_R}.
\]
Only exterior neighbors enter this product. By single-site averaging, $\mathbb P(\|G_D\|>R^6)\le |D|R^{-6}/\lambda$. Outside that event, on the inner boundary the entries on the left are bounded by $C(1+R^8)e^{-cR/2}$ whenever the shape bound holds. Hence the probability of exceeding any fixed inverse power tends to zero. This contradicts (B7) on MT because the Dirichlet block depends only on the potential. This proof uses neither a full-space inverse in operator norm nor an ordinary boundary value. Conversely every SI energy admits the ordinary limit by Sec.~III.2.1, and its exponential estimate gives a deterministic norm as above.

\subsubsection{7.5. Why a line as the entire kernel is impossible}

Suppose \(F,F'\) satisfy (W1) and (W2) for the same potential, with shapes \(m,m'\) having trivially intersecting kernels. Then \(m+m'\) is a norm. Let \(P_L\) be the projection on \(D_L\). Finite sums using (W2) give
\begin{equation}
F[H_V,P_L]F'=P_LF'-FP_L .
\tag{W3}
\end{equation}
The right side at fixed \(x,y\) equals \(F'_{xy}-F_{xy}\) for large \(L\). The left is a sum over oriented crossing bonds \(i,j\). Its summands are bounded in absolute value by
\[
\fitmath{0}{\exp\{-m(i-x)-m'(j-y)+o(L)\}\le\exp\{-c L+o(L)\}}
\]
uniformly for those bonds by (W1) in \(D_{L+1}\). Indeed \(m(i-x)+m'(j-y)\ge (m+m')(i)-m(x)-m'(y)-m'(i-j)\), and \(|i|_\infty\ge L\). There are only \(O(L^2)\) terms. Consequently \(F=F'\), so the shapes coincide.

Suppose rank two has positive probability. Condition on that invariant event. Its kernel is a random line. The distribution on the compact space of lines is invariant under signed coordinate permutations. No line is fixed by all of them. Invariance under all single-coordinate sign flips would force a coordinate axis, and a permutation moves that axis. Hence there are two disjoint open sets of lines of positive conditional probability. These events are measurable since \(m\) is determined by its rational values and its zero directions are a closed set on the sphere. Condition separately on rank two and membership of the kernel in each set. Both conditioning events are shift invariant. By \S 7.4 both laws still have the same potential marginal \(P\).

Draw a single \(V\) with that law, then sample the two matrices using the corresponding conditional laws given this same \(V\). These kernels exist on countable products of standard Borel spaces. Almost surely the two different kernel lines have trivial intersection. Identity (W3) forces the matrices to agree, contradicting the disjoint sets of kernel lines. This rules out rank two. Together with \S 7.4 it proves Theorem A.

\subsubsection{7.6. A formulation involving only positive heights}

For a finite matrix on \(D_R\) with nonzero entries define
\[
B_R(F)=\min_{u\in\mathbb S^2}
  \frac1R\max_{\substack{x,y\in D_R\\|u\cdot(y-x)|\le2}}
             \big|\log |F_{xy}|\big| .
\]
Only finitely many subsets of pairs occur, so this is the minimum over a fixed finite family of continuous functions on the nonzero-entry domain. The slab permits integer rounding in any orientation.

On MT, under any limiting law choose \(u\) normal to a plane in the kernel. Since \(m(w)\le m(u)|u\cdot w|\), (W1) implies \(B_R\to0\). On SI write \(m(w)\ge c|w|_2\) with deterministic \(c>0\). For every unit \(u\) choose a unit vector perpendicular to it, multiply by \(R\) and round to the nearest lattice point \(y\). It belongs to \(D_R\), lies within the slab with \(x=0\), and has length at least \(R-\sqrt3/2\). Thus \(\liminf B_R\ge c\) by (W1).

For integers \(N\ge L\ge1\) and \(\epsilon>0\), let \(\mathcal O_{L,N,\epsilon}\) be the event that there exist a unit \(u\) and an integer \(K\) with \(L\le K\le N\) for which the normalized maximum above is strictly below \(\epsilon\) for all integer \(R\in[K,2K]\) with that same \(u\). Require nonzero entries in the tested cubes. We have
\begin{equation}
\begin{gathered}
E\in{\rm MT}\quad\Longleftrightarrow\quad
 \forall L\ge1,\ \forall\epsilon>0,\\
\lim_{N\to\infty}\liminf_{\eta\downarrow0}
 P\{G(E+i\eta)\in\mathcal O_{L,N,\epsilon}\}=1 .
\end{gathered}
\tag{W4}
\end{equation}
The event is open since for fixed \(u,K\) there are only finitely many strict tests. For MT, failure would give \(\eta_j\downarrow0\), \(N_j\to\infty\) with probabilities bounded away from one. Take a joint weak limit along a subsequence. For every fixed \(N\), inclusion and the open-set inequality bound its probability of \(\mathcal O_{L,N,\epsilon}\) away from one by the same amount. This contradicts almost sure eventual success with one common normal proved above. For SI take \(\epsilon<c/2\). For each fixed \(N\) use almost sure convergence of all entries as height decreases. There are only finitely many distinct tests for fixed \(N\), so the upper limit of the probability is bounded by the probability that some \(K\ge L\) has \(B_K(F)\le\epsilon\). This latter bound tends to zero as \(L\to\infty\). No interchange of height and radius limits has been made.
\section{Joint Continuity of the Typical Fractional-Moment Rate}\label{sec:p3-cont}

\subsection{CT1. The statement}

References Z1--Z4 and LS1--LS5 in this section and Supplement~III refer to Secs.~SP1 and SP2 of the Supplement, respectively. The first establishes the cut formula for $m_s$; the second gives uniform logarithmic estimates and the shape argument for stationary real inverses. D1 denotes the model and dynamical convention of Sec.~II.1.

Write \(\theta=(\lambda,E)\) and \(\mathcal S=\{\lambda>0,\ |E|\le6+\lambda\}\). Use precisely the SI and MT sets of D1. Let \(m_s\), \(0<s<1\), be the real fractional-moment decay rate in Z1. Then
\begin{equation}
a(\theta)=\lim_{s\downarrow0}\frac{m_s(\theta)}{s}
 =\sup_{0<s<1}\frac{m_s(\theta)}s
\tag{CT1}
\end{equation}
is finite and \textbf{jointly continuous on \(\mathcal S\)}. It is positive throughout SI and zero throughout MT. At every relative boundary point, including isolated MT points if any, all \(m_s\) tend to zero from SI uniformly after division by \(s\). In particular an SI region cannot terminate by a jump from a positive typical exponential rate to transport. No smoothness of the boundary, relation to dc conductivity, or critical power law is assumed.

Here is a direct observable for the same assertion at \textbf{every} energy. Take \(Q_L=[0,L]^3\cap\mathbb Z^3\) inside the Dirichlet cube \(D_{L^2}\) of Z1. Denote its low and high faces in direction \(j\) by \(F_j^-,F_j^+\). At deterministic \(\theta\) all the finite inverses \(G=(H_{D_{L^2}}-E)^{-1}\) exist almost surely. Define
\begin{equation}
\begin{gathered}
X_{j,L}=\frac1L\left[-\log
    \max_{x\in F_j^-,\,y\in F_j^+}|G(x,y)|\right]_+,\\
A_L=\operatorname{median}(X_{1,L},X_{2,L},X_{3,L}).
\end{gathered}
\tag{CT2}
\end{equation}
For every compact \(K\subset\mathcal S\) and every finite \(p\ge1\),
\begin{equation}
\lim_{L\to\infty}\sup_{\theta\in K}
       \mathbb E_\theta |A_L-a(\theta)|^p=0.
\tag{CT3}
\end{equation}
The same holds with the minimum in place of the median. At an SI point all three directions converge to \(a\). At MT at least two opposite-face pairs transmit at subexponential cost with probability tending to one. We do not claim a predetermined pair of directions at every exceptional energy. The uniformity in (CT3) concerns the indicated moments, without taking a supremum over the sample's own resonances.

In SI the number \(a\) has a direct typical meaning. For the real stationary inverse \(G_\infty\) below, in probability and every finite moment,
\begin{equation}
\frac{-\log |G_\infty(0,n e_i)|}{n}\longrightarrow a,\qquad i=1,2,3.
\tag{CT4}
\end{equation}
Thus the length obtained from typical logarithmic decay along a coordinate axis diverges on \textbf{every} approach in SI to MT. The geometry is the original unfilled transport set. A detached component with continuously vanishing rate on its boundary remains a possibility.

The essential use of dimension three is in LS5 and CT3 below. The proof does not identify a distributional limit at an exceptional energy with a measurable function of the potentials. Instead it works in any stationary limit with the local estimates of LS. Lower semicontinuity from (Z1) alone would allow a drop to zero without any precursor in SI.

\subsection{CT2. The stationary inverse in SI}

Use \(d(x,y)=[-\log |G(x,y)|]_+\) from LS. Fix \(\theta\) in SI. By Z1--Z4, for fixed \(s\in(0,1)\) some \(B_l(\theta)<1\). The strict inequality persists on a neighborhood by finite-volume continuity. Iteration of (Z8) gives
\begin{equation}
\mathbb E|G_{D_R(x)}(x,u)|^s\le C e^{-cR}
 \qquad(\|u-x\|_\infty=R)
\tag{CT5}
\end{equation}
uniformly on that neighborhood. Here \(D_R(x)=x+D_R\) and \(R\) is a large integer. Each step advances at most \(l+1\) and the last factor is bounded by (Z6).

For any larger finite restriction containing the small cube and its neighbors, the difference of its \((x,y)\) entry from that of the small cube, \(y\) in the small cube, is a sum of products of the first entry in (CT5) and a larger inverse entry from the outside endpoint to \(y\). Hopping coefficients have modulus one. H\"older at \(s/2\), (Z6) and boundary counting bound its \(s/2\) moment by \(C R^2e^{-cR/2}\). This applies on a common iid sample with no independence assumption on the two factors. It proves the Cauchy property for each entry by comparison through a common centered subcube. Hence all fixed entries of growing interior restrictions converge in probability to the same measurable inverse \(G_\infty\). One can take almost sure limits on a common sequence by summability. Passing the finite equations to the limit gives the inverse equations entrywise. No bounded inverse on the spectrum is asserted.

The same comparison applies to any stationary limiting kernel at this SI point, using the inverse equation, (CT5), and (Z6) in the limit. Hence this kernel must equal \(G_\infty\). Along \(\theta_j\to\theta\) in SI couple the same dimensionless uniforms, approximate the kernels by a common fixed cube with this uniform error, then use continuity in probability of the finite inverse at the deterministic point. Thus all fixed entries converge in probability and their logarithmic costs converge in all finite moments by LS2. This argument also identifies the limit from positive height by uniform contraction at small height.

The law in SI is ergodic under translations and cubically invariant by the construction as a covariant function of iid variables. By LS3 its shape is a deterministic seminorm \(\mu_\theta\). It is a norm. Indeed (Z8) and (Z6) give exponential fractional-moment decay to any site by passage to the infinite kernel. Markov's inequality gives a positive linear lower bound on the cost in every direction with a common coefficient. Coordinate sign changes and permutations imply
\begin{equation}
\begin{gathered}
\mu_\theta(v)\ge a_0(\theta)\|v\|_\infty,\qquad
 a_0(\theta)\\
=\mu_\theta(e_1)=\mu_\theta(e_2)=\mu_\theta(e_3)>0 .
\end{gathered}
\tag{CT6}
\end{equation}
Average over sign flips of all coordinates except a maximizing one and use convexity. Define \(a_0=0\) on MT for now. The bounds on nearest-neighbor costs and defects in LS2 yield a common upper bound on \(a_0\) on compact parameter ranges. The part discarded in \(d\) is \(\log^+|G|\), of uniformly bounded moments by (Z6).

At fixed SI parameters,
\begin{equation}
\begin{gathered}
\frac1L\max_{x,y\in Q_L}
 |d_\infty(x,y)-\mu_\theta(y-x)|\ \longrightarrow\ 0\\
\text{in probability}
\end{gathered}
\tag{CT7}
\end{equation}
by LS3. On a sufficiently small SI neighborhood the comparison between entries on \(Q_L\) of \(G_{D_{L^2}}\) and \(G_\infty\) costs at most \(e^{-c' L^2}\) simultaneously with probability tending to one. Use the earlier \(s/2\) estimate on a cube of radius \(\lfloor L^2/3\rfloor\) about each \(x\) and the union bound. Thus (CT7) gives convergence of all three \(X_{j,L}\) at this fixed point to \(a_0\), since each face pair contains an axial displacement of length \(L\) and every displacement between the faces costs at least \(a_0 L\) in the norm.

\subsection{CT3. A two-dimensional minor excludes simultaneous exponential barriers at MT}

For \textbf{arbitrary} sequences \(\theta_L\to\theta\in{\rm MT}\), including those in SI, and every \(\delta>0\),
\begin{equation}
\mathbb P_{\theta_L}\{\text{at least two of the }X_{j,L}\text{ exceed }\delta\}\to0 .
\tag{CT8}
\end{equation}
One may change the enclosing cube provided the test cube lies inside and its bulk points recede from the boundary. No comparison with a weak-disorder mobility-edge position enters this estimate.

Suppose on a subsequence two specified directions, say 1 and 2, exceed \(\delta\) with probability at least \(b>0\). For \(i=1,2\) define
\[
\begin{gathered}
d_i(x)=-\log\max_{y\in F_i^-}|G(x,y)|,\\
f_i(x)=\min\big\{cL,[d_i(x)-\delta L/4]_+\big\},\qquad c=\delta/2 .
\end{gathered}
\]
With probability tending to one \(f_i=0\) on \(F_i^-\) for both \(i\). Each diagonal entry there has \(\mathbb P\{-\log|G(x,x)|>\delta L/4\}\le C e^{-c' L}\) by LS2, and there are \(O(L^2)\) sites. On the assumed event \(f_i=cL\) on \(F_i^+\). Condition on the intersection of these events, of probability at least \(b/2\). All estimates requiring site independence are applied before conditioning.

Let \(f=(f_1,f_2)\). For the unit square with corners \(x,x+e_1,x+e_1+e_2,x+e_2\), write \(\mathcal D_x(f)\) for the signed area of their four images in this order. For arbitrary image points \(u_0,\ldots,u_3\), including intersecting edges, define this as \(\frac12\sum_{j=0}^3 u_j\wedge u_{j+1}\), \(u_4=u_0\), where \(u\wedge v=u_1v_2-u_2v_1\). This is translation invariant in the image. Interior edges cancel on summation. On each plane of fixed third coordinate the outer boundary maps to the four sides of the square \([0,cL]^2\) with specified corners. Backtracking along a side cancels in the edge sum. Hence
\begin{equation}
\frac1{L^3}\sum_{x\in\{0,\ldots,L-1\}^3}\mathcal D_x(f)=c^2
\tag{CT9}
\end{equation}
on the conditioned event.

Choose \(x\) uniformly among these roots independently after conditioning. Translate the environment, kernel and differences \(f(x+u)-f(x)\) to this root. Every fixed neighborhood of the root stays inside the cube with probability tending to one. Finite-dimensional laws are tight by LS2 and the factor \(2/b\) on probabilities. Extract a common stationary limit of the fields and increments. Stationarity follows by shifting the uniform root by a fixed vector, losing only a vanishing boundary fraction. Despite conditioning, the marginal potential in the limit is iid. For each bounded continuous local observable the empirical average over roots converges in mean square under the original law to its iid mean, since only \(O(L^3)\) of \(L^6\) pairs of translates have overlapping supports. Its expected absolute deviation after conditioning tends to zero as well. The dimensionless variables always have the same original law and the coefficients tend to \(\theta\). All uniform tail bounds pass with a fixed factor, including those for the moving terminal face. Thus the limiting kernel obeys (LS1)--(LS2), which suffice for LS3--LS5.

Write \(F_i(u)\) for the limiting increments, \(F_i(0)=0\), and \(F=(F_1,F_2)\). They have stationary differences
\[
F(u+v)-F(u)=F(v)\circ T_u,
\]
where \(T_u\) shifts the rooted fields and recenters the increments. This identity passes from the finite differences. By Lipschitz clipping and the face estimate of LS2,
\begin{equation}
\begin{gathered}
\sup_{u\in\mathbb Z^3}\mathbb E[(|F_i(u)|-d(0,u))_+^p]<\infty\\
(1\le p<\infty).
\end{gathered}
\tag{CT10}
\end{equation}
Here \(d\) is the cost for the limiting kernel. There is no growing factor in the face area. Neighbor differences have bounded moments of every finite order. Thus the local signed area, quadratic in differences, is uniformly integrable, and (CT9) implies
\begin{equation}
\mathbb E\mathcal D_0(F)=c^2.
\tag{CT11}
\end{equation}

Let \(\mathcal I\) be the full shift-invariant sigma field of the joint limit and put \(B e_j=\mathbb E[F(e_j)\mid\mathcal I]\) for the columns of a random \(2\times3\) matrix \(B\). For every fixed integer \(v\),
\begin{equation}
F(nv)/n \longrightarrow Bv\quad\text{in }L^2 .
\tag{CT12}
\end{equation}
The mean ergodic argument of LS3 for translation by \(v\) gives an \(L^2\) limit. It is invariant under \emph{every} shift \(w\), since \(F(nv+w)-F(w)-F(nv)\) has \(L^2\) norm at most \(2\|F(w)\|_2\). Conditioning the sum of translates on \(\mathcal I\) and using additivity of conditional means identifies the limit.

For the square \([0,n]^2\) in the first plane, the sum of its unit areas has expectation \(n^2\mathbb E\mathcal D_0(F)\). Its boundary sum differs in mean absolute value by \(o(n^2)\) from the boundary sum for the linear map \(u\mapsto Bu\). To verify this write \(R(u)=F(u)-Bu\). On the four sides \(\sup_u\|R(u)\|_{L^2}=o(n)\) by (CT12) on the axes, stationarity of increments and decomposition at each initial corner. The supremum here is of norms. On an oriented edge denote the increment by \(\Delta\). The difference of wedge sums consists of \(R\wedge\Delta F\) and \(Bu\wedge\Delta R\). Sum the latter by parts around the loop to place \(\Delta\) on \(Bu\), using \(R\) at the next endpoint. All increments used with \(R\) are bounded in \(L^2\), so each of \(4n\) terms costs \(o(n)\). It follows that
\begin{equation}
\mathbb E\mathcal D_0(F)=\mathbb E[(B e_1)\wedge(B e_2)] .
\tag{CT13}
\end{equation}
This is the discrete identity for a minor of a gradient, often called a null Lagrangian. Conditional means are essential when the limiting law is not ergodic.

By (CT10), (CT12) and (LS3), \(|(Bv)_i|\le\alpha(\omega,v)\) almost surely for all integer \(v\) simultaneously. Homogeneity and continuity extend this to real \(v\). At this MT parameter LS5 gives \(\dim\ker\alpha\ge2\) almost surely. Every vector in this kernel is killed by \(B\), so its rank is at most one. This contradicts (CT11) by (CT13) and proves (CT8). In particular a rank-one random shape at an exceptional energy cannot hide a jump in the median.

The convergence of \(A_L\) to zero holds in every finite moment. Indeed each \(X_{j,L}\) is bounded above by \(d(x,x+L e_j)/L\) for one deterministic face point \(x\), with uniformly bounded higher moments by LS2. This already proves continuity of \(a_0\) at every MT point. Otherwise choose \(\theta_j\to\theta\) in SI with \(a_0(\theta_j)\) bounded below and \(L_j\to\infty\) individually large enough for the fixed-parameter convergence in CT2. This contradicts (CT8).

\subsection{CT4. The small-power limit and typical decay in SI}

The identification of the rates requires control of atypically large transmissions. A shape limit with no speed by itself gives only one inequality. We prove the reverse via a sequence of Dirichlet tests on growing cubes. In this section the parameters are fixed in SI. Write \(a_*=a_0(\theta)>0\).

First, by (Z12), \(m_s/s\) is nonincreasing as \(s\) increases. At fixed \(l\), (Z8) bounds the \(s\)-moment of \(G_\infty(0,Ne_1)\) by
\(C_{s,\theta} B_l^{\lfloor (N-1)/(l+1)\rfloor}\) if \(B_l<1\). Take the finite-box limit first. Jensen gives the lower bound \(\exp(-s\mathbb E d_\infty(0,Ne_1))\) for the same moment. Taking \(N\to\infty\) and using (Z1) shows
\begin{equation}
m_s/s\le a_*.
\tag{CT14}
\end{equation}
To prove the converse fix \(0<\zeta<1/10\). For a cube \(D_n\) let \(\partial^-D_n\) be its inner boundary and use the following passing condition at parameters \(n,t,h\), with \(0<t<1/4,\ h>0\).
\begin{equation}
\max_{x\in D_{\lfloor tn\rfloor}}
 \sum_{(u,w)\in\partial_eD_n}|G_{D_n}(x,u)|
 \le e^{-hn}.
\tag{CT15}
\end{equation}
A solution \(v\) of \((H-E)v=0\) in a passing cube has absolute values at these \(x\) bounded by \(e^{-hn}\) times the largest value on exterior neighbors. This follows by restricting the equation. For every fixed \(t<\zeta/4\), the probability of failure with \(h_0=(1-\zeta)a_*\) tends to zero as \(n\to\infty\). Indeed (CT7), applied on a larger scaled cube by LS3, gives cost at least \((1-t)a_* n-o_{\mathbb P}(n)\) from the core to both boundary layers for the infinite kernel. Restrict its equation as in LS4. With probability \(1-O(1/n)\), \(\|G_{D_n}\|\le n^4\) by the Wegner estimate. Thus only polynomial factors are lost, proving the claim.

Here are the details of the iteration. Use
\[
\begin{gathered}
t_j=t_0(j+1)^{-2},\quad
 K_j=K_0(j+1)^2,\\
n_{j+1}=K_j n_j,\quad
 h_{j+1}=h_j(1-10t_j-20/K_j)
\end{gathered}
\]
with \(t_0>0\) sufficiently small and \(K_0\) a sufficiently large integer, so \(t_0<\zeta/4\), \(K_0\ge100\) and \(\sum_j(10t_j+20/K_j)<\zeta\). Hence \(h_j\ge(1-2\zeta)a_*\). Write \(p_j\) for the failure probability at these parameters.

Set \(n=n_j,N=n_{j+1},t=t_j,t'=t_{j+1},h=h_j\). Take a grid of step \(\lfloor tn\rfloor\) and all cubes of radius \(n\) centered on it contained in \(D_N\). There are at most \(C(K_j/t)^3\) cubes for large starting \(n_0\). Except with probability \(C(K_j/t)^6p_j^2\) no two disjoint grid cubes fail, by independence of disjoint restrictions. If a failure exists, all failing centers are within \(2n\) of one chosen failing center. Require also
\begin{equation}
\|G_{D_r}\|\le e^{thn}
 \qquad (0\le r\le N)
\tag{CT16}
\end{equation}
for the concentric cubes at the integer radii. This costs probability at most \(C_\theta N^4e^{-thn}\) by the union bound. Everywhere below \(n_0\) can be chosen so that \(\log(C N^2)\le thn\) for all \(j\), since \(n_j=n_0 K_0^j(j!)^2\).

Let \(v=G_{D_N}(\cdot,u)\) with \(u\in\partial^-D_N\) and \(M(r)=\max_{D_r}|v|\). At radius \(r\le N-1\) the equation in \(D_r\) is homogeneous. From (CT16),
\[
M(r)\le C N^2 e^{thn}\max_{\|x\|_\infty=r+1}|v(x)|.
\]
For \(r\le N-d_n\) with \(d_n=n+\lceil tn\rceil+3\), the nearest grid center to each such \(x\) is within \(\lfloor tn\rfloor\) of it. Its cube is inside \(D_{N-1}\), hence homogeneous, with exterior neighbors in \(D_{r+d_n}\). If all these cubes pass, it follows that
\begin{equation}
M(r)\le e^{-(1-2t)hn} M(r+d_n).
\tag{CT17}
\end{equation}
At any other step of length \(d_n\) use just \(M(r)\le M(r+d_n)\). This use of the running maximum removes any need for an outward-directed path between cubes.

Take successive steps of \(d_n\) starting at \(\lfloor t'N\rfloor\) as long as the next radius is at most \(N\). At most eight of the steps can encounter a failing center. Indeed their radii plus one are all within \(2n+tn\) of the maximum norm of a single chosen failing center. The number of successful steps is at least
\[
\left\lfloor\frac{N-\lfloor t'N\rfloor}{d_n}\right\rfloor-8
 \ \ge\ K_j(1-3t)-9,
\]
using \(d_n\le(1+2t)n\) for large \(n_0\). Multiply (CT17), bound \(M(N)\) by (CT16), then sum over outgoing bonds at radius \(N\), paying at most one further \(e^{thn}\). The resulting exponent of decay divided by \(N\) is at least
\[
h\left[(1-2t)(1-3t-9/K_j)-2t/K_j\right]\ge h_{j+1}.
\]
All choices were simultaneous in \(u\). Thus
\begin{equation}
p_{j+1}\le C(K_j/t_j)^6p_j^2+C_\theta n_{j+1}^4 e^{-t_j h_j n_j}.
\tag{CT18}
\end{equation}
Choose \(A\) so large that
\(C(K_j/t_j)^6\exp[-A(3/2)^j/2]\le1/2\) for every \(j\), possible by polynomial growth in \(j\). Increase \(n_0\) so the last term in (CT18) is at most \(\frac12\exp[-A(3/2)^{j+1}]\) for all \(j\). The factorial growth above and \(h_j\ge a_*/2\) suffice. Increase \(n_0\) again until the initial failure probability is at most \(e^{-A}\). Induction gives \(p_j\le e^{-A(3/2)^j}\). In particular \(p_j=o(n_j^{-B})\) for every fixed \(B\), since \(\log n_j=O_{n_0,K_0}(j\log(2+j)+1)\).

For \(n=n_j\) use \(s_n=C_*\log n/n\) in Z1, \(C_*>0\) fixed. We evaluate a single finite lower bound on the rate at this power. For \(0<s\le1/4\) the constants in (Z6) and the first branch of (Z7) are bounded uniformly as \(s\downarrow0\). Indeed the factors \(A_{2s}\) and \(D_{s,2s}\) in Z2 remain bounded. With \(n_L\) there denoting the bond count, the whole prefactor including this count is \(O_\theta(n^6)\). On a pass, each exit entry is at most \(e^{-h_j n}\). On failure use Cauchy--Schwarz and (Z6). This gives
\[
B_n(\theta;s_n)
 \le C_\theta n^6\left(e^{-h_j n s_n}+p_j^{1/2}\right).
\]
Choose \(C_*\) large enough that \(6/C_*<\zeta a_*\). Applying (Z1) with this one test for each fixed \(s_n\), then sending \(j\to\infty\), yields
\[
\begin{gathered}
\sup_{s>0,\ s<1} m_s/s
 \ge\liminf_j\frac{[-\log B_n(\theta;s_n)]_+}{(n+1)s_n}\\
\ge (1-2\zeta)a_* -6/C_* .
\end{gathered}
\]
Let \(\zeta\downarrow0\). Together with (CT14) this proves \(a=a_0\) in SI. The same equality on MT follows from Z4. The argument never uses a thermodynamic rate limit at a volume-dependent power. It uses a different finite test in a supremum of already defined fixed-power rates.

\subsection{CT5. Joint continuity and uniform convergence}

By (Z1) and (CT1), \(a\) is lower semicontinuous as a supremum of continuous finite tests. In SI the proof of LS3 gives
\begin{equation}
a(\theta)=\inf_{k\ge1}
 \frac{\mathbb E_\theta d_\infty(0,k e_i)+C}{k},
\tag{CT19}
\end{equation}
with a constant \(C\) on a compact neighborhood from (LS2), independent of \(k\). The expectations are continuous by CT2. This proves upper semicontinuity in SI. At MT continuity was proved in CT3. The order of the two limits in (CT1) matters. In fact the monotonicity in \(s\) and lower semicontinuity give
\begin{equation}
\lim_{s\downarrow0}\sup_{\theta\in K}
 \left|a(\theta)-m_s(\theta)/s\right|=0
\tag{CT20}
\end{equation}
for every compact \(K\subset\mathcal S\). For any tolerance the open sets where the difference is strictly below tolerance increase to cover \(K\) as \(s\downarrow0\). Take a finite subcover.

It remains to prove the finite-box statement in a varying SI neighborhood. Suppose \(\theta_L\to\theta\in{\rm SI}\). Given \(0<h<a(\theta)\), choose \(0<s<1\) and one \(l\) with \(-\log B_l>(l+1)sh\) at \(\theta\), possible by CT4 and Z1. This persists for all large \(L\). For every opposite-face pair iterate (Z8) in \(D_{L^2}\) for \(\lfloor (L-1)/(l+1)\rfloor\) steps. The sites used are far from the outer boundary and the initial separation is at least \(L\). Thus for each \(0<h'<h\),
\begin{equation}
\mathbb P_{\theta_L}\{X_{i,L}<h'\}
 \le C_l L^4 e^{-s(h-h')L}\longrightarrow0
\tag{CT21}
\end{equation}
by (Z6) and Markov's inequality. For the upper side we need only
\begin{equation}
\limsup_{L\to\infty}\mathbb E_{\theta_L} X_{i,L}
 \le a(\theta).
\tag{CT22}
\end{equation}
Bound \(X_{i,L}\) by \(d(0,L e_i)/L\) in the actual finite box. Concatenate along the coordinate segment in steps of length \(k\) with one remainder, paying at most \(C\) in mean per join by LS2. Each fixed-length cost has mean converging to \(\mathbb E_\theta d_\infty(0,k e_i)\) uniformly over the starting points of the segment. Indeed cut to any fixed centered auxiliary cube of radius \(R>k\) around that point, use (CT5) and (Z6) as in CT2 to compare both inverses to the auxiliary one, then take \(R\) large. The logarithmic costs are uniformly integrable at fixed \(k\) by (LS2). The remainder has bounded mean at fixed \(k\). The limit superior is thus bounded by the expression in (CT19) for every \(k\). This proves (CT22). The lower tail statement (CT21) now forces convergence in probability to \(a(\theta)\), since the negative part of \(X_{i,L}-a(\theta)\) tends to zero in mean. The higher moment bounds from LS2 yield every asserted \(L^p\) convergence. Together with (CT8) this proves (CT3) by taking a convergent subsequence of any alleged violating parameter sequence in \(K\).

A related deterministic approximation is useful for the distinction between qualitative continuity and exact connectedness. Put
\[
\begin{gathered}
b_N(\theta)=\max_{1\le l\le N,\ s\in S_N}
     \frac{[-\log B_l(\theta;s)]_+}{s(l+1)},\\
S_N=\{1/j: j=2,\ldots,N+1\}.
\end{gathered}
\]
These are continuous, increasing in \(N\), and converge uniformly to \(a\) on every such \(K\), by (CT1), (Z1) and the same compactness argument as in (CT20). For all \(N\) they vanish identically on MT. This does not provide a computable accuracy for a given size or an exact decision of strict positivity from a finite string of failed tests.

\section{What a finite box can resolve}\label{sec:p3-finite}

\subsection{1. Proof of Theorem~\ref{thm:p3-D}: two boxes, strip propagation, and exact interpolation}

Work strictly with the uniform site law on $[-\lambda,\lambda]$, $\lambda$ in a compact positive interval, at $E=0$. The proof links two distinct finite-box inputs with different geometries and probability thresholds: a real-wall resampling box of even side scale $n\in 6\mathbb{N}$ and a complex-height strip test box of integer radius $m$. Throughout, radii and side lengths are kept distinct: $D_m=\{|x|_\infty\le m\}$ has radius $m$ (side length $2m+1$), whereas $\Lambda_n=D_{n/2-1}=\{|x|_\infty<n/2\}$ has radius $n/2-1$ (side length $n-1$), inner core $\chi_n=1_{\{|x|_\infty<n/6\}}$ (radius $n/6-1$), and single outer wall $\Gamma_n=1_{\{|x|_\infty=n/2-1\}}$, separated by an $\ell^\infty$ annulus of width $n/3$.

\textbf{Two cuts in different boxes.} By the real-wall resampling estimate in Supplement~IV (Eq.~(C7), which invokes the finite-volume spectral-measure bound of Aizenman \emph{et al.}~\cite[Appendix~A, Theorem~A.1]{ASFH00} to reach $\mathrm{SI}$), there exists a sufficiently small fixed probability threshold $p>0$ such that if, at a large admissible $n\in 6\mathbb{N}$ and $B\ge 4\log n-\log 2$,
\begin{equation}
 \mathbb{P}\bigl\{\|\Gamma_n H_{\Lambda_n}^{-1}\chi_n\|>e^{-B}\bigr\}\le p,
\tag{SP1}
\end{equation}
then $0\in\mathrm{SI}$ and the typical axial rate satisfies $a(\lambda,0)\ge cB/n$. (On $\mathrm{SI}$, the limit $a=\lim_{k\to\infty}-k^{-1}\mathbb{E}\log|G(0,ke_1)|$ agrees with the rate $a(\lambda,0)$ of Theorem~\ref{thm:p3-B}, as shown in Section~\ref{sec:p3-cont} and Supplement~IV.4.)

Choose the four parameters in the following strict order: \emph{first} the resampling probability $p$, \emph{second} the scale multiplier $K$, \emph{third} the spectral-averaging cutoff $D$, and \emph{fourth} the interpolation order coefficient $\delta$.

\begin{enumerate}
\item \emph{Probability $p$.} Fix $p>0$ small enough for (SP1) to imply $0\in\mathrm{SI}$ and $a(\lambda,0)\ge cB/n$.
\item \emph{Scale multiplier $K$.} Put $n=6\lceil Km/6\rceil$ with a fixed large integer $K$. In the annulus of width $n/3$ separating the core $\chi_n$ from the wall $\Gamma_n$, reserve a buffer of at least $3m$ on each side and apply the source-free strip propagation bound of Supplement~IV.3 (Eq.~(S6)) to the translated radius-$m$ test boxes $D_m$ across the remaining strip of thickness $R\asymp n$. Because $P_{\mathrm{s}}=54^{-80^3}<P_0=(2\cdot 17^3)^{-6\cdot 11^3}$, tests on disjoint boxes are independent, and the hypothesis of Theorem~\ref{thm:p3-D} provides a single good event for the entire height interval $[m^{-3},2m^{-3}]$, real symmetry (transposition) gives the same block norm from core to wall. Outside probability $CK^3 e^{-cK}$,
\begin{equation}
\begin{aligned}
 \|\Gamma_n(H_{\Lambda_n}-it)^{-1}\chi_n\|
 &\le t^{-1}\bigl(Ct^{-2}e^{-\log^2 m}\bigr)^{cK}\\
 &\le e^{-\gamma_K\log^2 m}
\end{aligned}
\tag{SP2}
\end{equation}
uniformly for all $t\in[m^{-3},2m^{-3}]$ and all sufficiently large $m$, with $\gamma_K>0$ (since $t^{-2}\le m^6$ is absorbed into $e^{-\log^2 m}$). Fix $K$ large enough that $CK^3 e^{-cK}<p/2$.
\item \emph{Spectral-averaging cutoff $D$.} Single-site spectral averaging on $\Lambda_n$ bounds $\mathbb{P}\{\|H_{\Lambda_n}^{-1}\|>Dm^3\}\le C|\Lambda_n|/(Dm^3)\le CK^3/D$. Fix $D$ large enough (given $K$ and $p$) that $CK^3/D<p/2$. By a union bound, (SP2) and $\|H_{\Lambda_n}^{-1}\|\le Dm^3$ hold simultaneously outside probability $p/2+p/2=p$.
\item \emph{Extrapolation at the inverse-volume scale and choice of $\delta$.} Set $h=m^{-3}$ and take $j+1$ equispaced nodes $t_l=h(1+l/j)$, $0\le l\le j$, in $[h,2h]$. The Lagrange basis weights at $t=0$ satisfy
\[
 \sum_{l=0}^j |L_l(0)|
 =\sum_{l=0}^j \prod_{r\ne l}\frac{t_r}{|t_r-t_l|}
 \le \sum_{l=0}^j \frac{(2j)^j}{l!(j-l)!}
 \le (4e)^j.
\]
For any real eigenvalue $x\ne 0$ of $H_{\Lambda_n}$, scalar Lagrange interpolation of $t\mapsto (x-it)^{-1}$ at $t=0$ has the exact remainder
\begin{equation}
 \left|\frac{1}{x}-\sum_{l=0}^j\frac{L_l(0)}{x-it_l}\right|
 =\frac{1}{|x|}\prod_{l=0}^j \frac{t_l}{\sqrt{x^2+t_l^2}}.
\tag{SP3}
\end{equation}
Indeed, $1-(x-it)\sum_{l=0}^j L_l(t)/(x-it_l)$ is a polynomial of degree $j+1$ in $t$ vanishing at every node $t_0,\dots,t_j$ and taking value $1$ at $t=-ix$; hence it equals $\prod_{l=0}^j (t-t_l)/(-ix-t_l)$. Evaluating at $t=0$, dividing by $x$, and taking moduli yields (SP3).

On the spectral-averaging event, every eigenvalue $x$ of $H_{\Lambda_n}$ obeys $|x|\ge h/D$. Each factor in (SP3) is therefore bounded by
\[
 \frac{t_l}{\sqrt{x^2+t_l^2}}\le \rho_D:=\frac{2D}{\sqrt{1+4D^2}}<1.
\]
Applying the spectral theorem to $H_{\Lambda_n}$ before projecting onto $\Gamma_n$ and $\chi_n$, and inserting (SP2) at each node $t_l$, gives
\begin{equation}
 \|\Gamma_n H_{\Lambda_n}^{-1}\chi_n\|
 \le (4e)^j e^{-\gamma_K\log^2 m} + Dm^3\rho_D^{j+1}.
\tag{SP4}
\end{equation}
Now fix the interpolation order coefficient $\delta>0$ so that $0<\delta\log(4e)<\gamma_K/2$, and set $j=\lfloor\delta\log^2 m\rfloor$. For all sufficiently large $m$, both terms on the right of (SP4) are bounded by $\frac{1}{2}e^{-c'\log^2 m}$ (with $c'>0$ depending on $\gamma_K,\delta,\rho_D$), so $\|\Gamma_n H_{\Lambda_n}^{-1}\chi_n\|\le e^{-c'\log^2 m}$ outside probability $p$. Since $c'\log^2 m\ge 4\log n-\log 2$ for large $m$, (SP1) applies and yields $0\in\mathrm{SI}$ together with $a(\lambda,0)\ge c(c'\log^2 m)/n\ge c''\log^2 m/m$ and $\xi\le Cm/\log^2 m$.
\end{enumerate}

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{assets/Result.pdf}
\caption{Geometry and spectral extrapolation of the single-scale inverse-volume pass (Theorem~\ref{thm:p3-D}). (a) The real-wall resampling box $\Lambda_n=D_{n/2-1}$ (even side scale $n=6\lceil Km/6\rceil$, radius $n/2-1$, side length $n-1$) enclosing the inner core $\chi_n=1_{\{|x|_\infty<n/6\}}$ and single outer wall $\Gamma_n=1_{\{|x|_\infty=n/2-1\}}$, with the source-free strip across the width-$n/3$ annulus reserving $3m$ buffers on both sides for translated radius-$m$ test cubes $D_m$ (side length $2m+1$, core $I_m=D_{m/8}$, shell $O_m=D_m\setminus D_{m/2}$). (b) Complex-height interpolation nodes $t_l=m^{-3}(1+l/j)\in[m^{-3},2m^{-3}]$ extrapolating to the real-axis target $t=0$; on the spectral-averaging event all eigenvalues satisfy $|x|\ge m^{-3}/D$.}
\label{fig:single-pass}
\end{figure}

The exact remainder (SP3) is essential at the real-axis endpoint: on the spectral-averaging event $|x|\ge h/D$ with large $D$, the test heights $t_l\in[h,2h]$ can exceed the distance $|x|$ to the nearest pole, so a power-series expansion in $t_l/|x|$ fails, whereas $\rho_D=2D/\sqrt{1+4D^2}<1$ contracts for every finite $D$. Figure~\ref{fig:single-pass} summarizes the nested box geometry and the complex-height extrapolation.

The two corollaries in Theorem~\ref{thm:p3-D} follow immediately. For any $b\ge 3$ and $m\ge 2$, $[m^{-3},2m^{-3}]\subset[m^{-b},1]$, so a pass on $[m^{-b},1]$ implies the hypothesis. Moreover, at a common large starting size $m_0$, every passing scale $m\ge m_0$ satisfies $\xi\le Cm/\log^2 m$, hence $\log m\ge\log\xi-O(1)$ and therefore $m\ge c'\xi\log^2\xi$ for large finite $\xi$ (counting a missing scale as $\infty$). Because this bound holds pointwise for each passing scale, both the first passing scale and the start of permanent passage obey the same $c'\xi\log^2\xi$ lower bound without requiring monotonicity of the test in $m$.

\subsection{2. Real-wall calibration, matching obstruction, and conditional exponent tests}

While Theorem~\ref{thm:p3-D} is restricted to the uniform law at $E=0$, the real-wall framework of Supplement~IV extends to the one-parameter band-center disorder-shape family ($E=0$, $\lambda$ in a compact positive interval) with independent site density
\[
 \rho_s(x)=\tfrac{1}{2}\bigl(1+sP_4(x)\bigr)1_{[-1,1]}(x),\qquad |s|\le \tfrac{1}{2},
\]
where $P_4(x)=(35x^4-30x^2+3)/8$ is the fourth Legendre polynomial (distinct from $P_{\mathrm{s}}$ and the product law $P$). Every $\rho_s$ has fixed support $[-1,1]$, mean zero, and variance $1/3$, recovering the uniform box law at $s=0$.

Using $W_n=\|\Gamma_n H_{\Lambda_n}^{-1}\chi_n\|_{2\to 2}$, a smooth cutoff $h$ rising from $0$ on $(-\infty,1]$ to $1$ on $[2,\infty)$, $p_*=841^{-3}$, and $I=[p_*/4,p_*/2]$, Supplement~IV.1--IV.6 connects two real-wall readouts to the typical length $\xi=1/a$:
\begin{itemize}
\item \emph{Polynomial-barrier readout} $q_n=\mathbb{E}h(n^4 W_n)$: uniformly on compact positive disorder windows, $\mathrm{MT}$ forces $q_L>p_*$ at all large admissible $L$, whereas every hit $q_L\in I$ lies in $\mathrm{SI}$ and obeys
\[
\begin{gathered}
 \frac{c(\log L)^{1/3}}{(1+\log\log L)^{4/3}}\le\xi\le\frac{CL}{\log L},\\
 \frac{c_r L}{\log L}\le \ell_{r,A_r}\le C_r L,
\end{gathered}
\]
where $\ell_{r,A_r}$ is the real-axis $r$-moment envelope ($0<r<1$). The lower bound on $\xi$ uses a local cone obstruction, adaptive affine approximation on shells, and the full $3\times 3$ determinant (Supplement~IV.5).
\item \emph{Exponential-barrier readout} $Q_{m,N}=\mathbb{E}h(e^{m/(3N)}W_m)$: taking the observation side $m$ large first—specifically $m\ge\exp\{KN^3(1+\log N)^4\}$ for large trial length $N$—calibrates the typical length up to constants,
\[
 Q_{m,N}\in I \quad\Longrightarrow\quad cN\le\xi\le CN,
\]
via local path-cost concentration using the block-redraw method of Barez~\cite[Secs.~3.1--3.2]{Bar26} at a single energy (Supplement~IV.6).
\end{itemize}

This separation of scales exposes a structural \emph{matching obstruction} when comparing disorder shapes $s_0\ne s_1$ (Supplement~IV.7--IV.9). Writing $\mathcal{M}_{L,s}(u)=q_{2L}(s,\lambda_L)$ at a regular crossing $q_L(s,\lambda_L)=u\in I$ near a prescribed boundary point $c_s\in\mathrm{MT}$ with an incident $\mathrm{SI}$ collar, the shape derivative $\partial_s\mathcal{M}_{L,s}$ measures only a \emph{difference} of root velocities ($V_{j+1}-V_j$) across doubling scales and discards any common velocity $V$ shared by both sizes; by contrast, the log-scale count $\mathcal{T}$ retains that common stretch, which multiplies the detection power by $e^{-V}$. Two explicit controls in Supplement~IV.9—an empirical-moment statistic on the same i.i.d.\ sites and a scalar amplitude family with identical ordinary crossing curves—confirm that neither summable aligned step derivatives nor identical ordinary crossing curves force equal length exponents. Moreover, at fixed $L$ in the high-disorder tail $u\downarrow 0$ (a different order of limits, Supplement~IV.13 using Schenker's vertex-deletion expansion~\cite{Sch15}), $\partial_s\log\mathcal{M}_{L,s}(u)$ retains an explicit nonzero $O_L(1/\log\lambda_L)$ residual.

To bypass matching subtraction without assuming a strip scaling law~\cite{SO14} or monotonicity of roots, Supplement~IV.10--IV.11 establishes two conditional necessary and sufficient tests for a critical exponent $\nu_s=\lim_{d\downarrow 0}\log\xi(s,c_s+\sigma d)/\log(1/d)$ and its transfer across shapes, taking $m\to\infty$ first at each fixed trial length $N$ or rate $b=2^{-k}$: (i) the extreme-displacement extractors $p^\pm(Q_{m,N})$ over all roots at a generic level $u\in I$, and (ii) a two-width signed score test $\mathcal{J}^\pm_{m,2^{-k}}=\partial_s\log U^\pm_{m,2^{-k}}$ built from baseline-subtracted passing intervals without root derivatives. Neither test assumes or proves the existence of a critical exponent, universality across shapes, or uniqueness of a mobility edge; all remain open.

\subsection{3. Asymptotic resolution, two-sided variational bounds, and reentrance}

Across the full $(\lambda,E)$ phase diagram of Theorems~\ref{thm:p3-A}--\ref{thm:p3-B}, a long but finite localization length can make two energies difficult to distinguish in a simulation. The block statistic (CT2) separates them asymptotically without fitting a power law. On any compact parameter set, for a fixed resolution $\epsilon>0$, Markov's inequality and (CT3) give
\[
 \sup_{\theta}\mathbb{P}_\theta\{|A_L-a(\theta)|>\epsilon\}\to 0.
\]
For example, the test $A_L>\epsilon$ separates $\mathrm{MT}$ from the part of $\mathrm{SI}$ where $a\ge 3\epsilon$ with uniformly vanishing error. Taking $\epsilon$ smaller requires new box sizes; continuity alone gives no critical exponent.

There is also a deterministic two-sided approximation. The lower estimate $b_n$ comes from a successful finite cut. For the upper estimate $U_n$, Supplement~III optimizes over finite joint laws of the potential, inverse entries, and two auxiliary gradients. A feasible value $t$ requires both a mean slope at least $t$ and a mean oriented area at least $t^2$, preventing a single surviving direction from carrying a positive two-dimensional rate. Restriction to smaller boxes and compactness give
\[
 0\le b_n\uparrow a,\qquad U_n\downarrow a
\]
uniformly on compact parameter sets. The two bounds approach the same rate from opposite sides even when a finite test for exact vanishing is inconclusive.

The distinction matters for reentrance. On a compact cut $[l,r]$ starting in $\mathrm{MT}$ and ending in $\mathrm{SI}$, a localized interval followed by a return to $\mathrm{MT}$ exists exactly when
\[
 \max\{a(x): l\le x\le y\le r,\ a(y)=0\}>0.
\]
Indeed a positive value picks a localized point before a zero, and any such pair supplies a positive value. Supplement~III gives convergent bounds on this maximum. Identifying the zero set of the decay rate with $\mathrm{MT}$ leaves the number of connected components of that set as a separate question. Similarly, the count in Theorem~\ref{thm:p3-C} identifies the three spectral projections, while Theorem~\ref{thm:p3-A} uses a dynamical criterion at each energy. Equality of the latter boundary with that of the closed absolutely continuous support would require a further argument.

\setcounter{secnumdepth}{3}
\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing numerical computing services and AI infrastructure. The \href{https://zenodo.org/records/25899686/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25899686}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations. Gemini 4 Neon contributed to writing the manuscript.
\end{acknowledgments}

\appendix

\section{Spectral Averaging and Distinguished-Site Change}\label{app:p3-basis}

\subsection{A common set of energies}

Use the operator, cube and shift convention of Section~\ref{sec:p3-arch}. Write \(P\) for the independent product law, \(G(z)=(H-z)^{-1}\), \(m=G_{00}(E+i0)\) and \(\mu_x\) for the site spectral measures. Write \(n(E)dE\) for \(\mathbb E_P\mu_0(dE)\). Its absolute continuity is proved in \S 2. A superscript in parentheses indicates deletion. The index 0 is the physical origin. The statements below concerning typical energies hold after removing one deterministic Lebesgue-null set for each fixed \(\lambda>0\). It has zero spectral projection almost surely by \S 2 and countability of the sites.

The scalar Herglotz boundary theorem, polarization and Fubini give finite entrywise boundary values almost surely at almost all energies for the full lattice and all countably many finite deletions. The high-energy Neumann series shows \(G_{0j}(z)\) is not identically zero since the leading nonzero term counts shortest paths with a common sign. The determinant of each finite principal resolvent block is also not identically zero by its leading behaviour at imaginary infinity. These functions are of bounded type, being polynomials in linear combinations of Herglotz functions. Boundary uniqueness for their bounded analytic numerators and denominators implies their boundary values are nonzero almost everywhere. Intersect the full-measure sets.

At such an energy the event \(\Im m=0\) has probability zero or one. Conditional on all variables but one, \(m\) is a rational function of that variable by a Schur complement. Its imaginary part on the real line either vanishes identically away from poles or vanishes at only finitely many points. Thus the reality indicator is unchanged almost surely by resampling one site. Successive resampling makes it independent of every finite cylinder and hence of itself.

On the real branch \(\Im G\) is positive semidefinite on finite blocks and has zero row at 0. Symmetry makes \(G_{0j}\) real. Resampling \(V_j\) by a difference \(d\) gives \(m'=m-d G_{0j}^2/(1+d G_{jj})\). Reality of both diagonal values and \(G_{0j}\ne0\) force \(\Im G_{jj}=0\). Positivity gives an entirely real boundary matrix. Finite deletions then have real boundary matrices by \(G^{(A)}_{ij}=G_{ij}-G_{iA}G_{AA}^{-1}G_{Aj}\) for \(i,j\notin A\), passed to the boundary from the upper half-plane. No bounded inverse at real energy is required.

\subsection{The conditional spectral measures}

Fix the potential away from the origin. Write \(v=V_0\) and decompose

\[
\begin{gathered}
H_v=\begin{pmatrix}v& b^*\\ b&A\end{pmatrix},\\
p(z)=z+\langle b,(A-z)^{-1}b\rangle,\\
g_v(z)=\frac{1}{v-p(z)}.
\end{gathered}
\]

Here \(A\) acts on the lattice with the origin deleted, \(b\) has value \(-1\) at the six neighbours and zero elsewhere, and \(g_v\) is the diagonal resolvent of \(H_v\) at the origin by the Schur complement. Let \(\rho\) be the spectral measure of \(b\) for \(A\). Define

\begin{equation}
\begin{gathered}
p(E+i\eta)=u_\eta+i\eta D_\eta,\qquad
D_\eta=1\\
+\int\frac{d\rho(x)}{(x-E)^2+\eta^2}
\uparrow D(E)=1+\int\frac{d\rho(x)}{(x-E)^2}.
\end{gathered}
\tag{A2}
\end{equation}

The limit \(D\) may be infinite. The scalar Herglotz boundary theorem of Gesztesy and Tsekanovskii (Theorem 2.2(i),(ii)) gives \(p(E+i0)=u+iq\) finite for almost every \(E\), with \(q\ge0\). For each fixed real \(a\), the set where the boundary value equals \(a\) has Lebesgue measure zero, by applying uniqueness to \(p-a\). Its imaginary part in the upper half-plane is at least \(\operatorname{Im}z\). In particular we may discard the two values \(\pm\lambda\) for the calculation with the uniform law. All boundary sets and functions can be made Borel by testing limits over rational heights and using continuity for positive heights.

Let \(\mu_v\) be the origin spectral measure of \(H_v\). Consider the finite measure

\[
\Theta(dv,dE)=\frac{1_{[-\lambda,\lambda]}(v)}{2\lambda}\,dv\,\mu_v(dE).
\]

Its disintegration in the opposite order is \(\Theta(dv,dE)=K_E(dv)dE\), where, up to a null set of energies,

\begin{equation}
K_E(dv)=
\begin{cases}
\dfrac{1_{[-\lambda,\lambda]}(v)}{2\lambda\pi}
  \dfrac{q\,dv}{(v-u)^2+q^2},&q>0,\\[5pt]
\dfrac{1_{\{|u|<\lambda\}}}{2\lambda}\,\delta_u(dv),&q=0.
\end{cases}
\tag{A3}
\end{equation}

Indeed, test against \(f(v)h(E)\) with \(f\) continuous on \([-\lambda,\lambda]\) and \(h\) continuous with compact support. Replace \(\mu_v\) by \(\pi^{-1}\operatorname{Im}g_v(E+i\eta)dE\), which is its Poisson convolution and converges weakly to \(\mu_v\). Integrating first in \(v\) yields an integral of \(f\) against a Poisson kernel of centre \(u_\eta\) and width \(\eta D_\eta\), restricted to \([-\lambda,\lambda]\) and divided by \(2\lambda\). Its absolute value is bounded by \(\|f\|_\infty/(2\lambda)\). The two limits in (A3) follow from continuity and the approximate identity, excluding only the two endpoint values on the real branch. Dominated convergence gives the stated identity of measures, since finite sums of product tests determine the measure.

To identify the components in (A3), we check each fibre at fixed \(v\). On the full Lebesgue measure set where the boundary value of \(p\) exists and differs from \(v\), the density of \((\mu_v)_{\rm ac}\) is

\[
\frac{1}{\pi}\operatorname{Im}g_v(E+i0)=
\begin{cases}
\dfrac{q}{\pi((v-u)^2+q^2)},&q>0,\\[4pt]
0,&q=0.
\end{cases}
\]

This follows from part (v) of the same theorem and boundary uniqueness for \(p-v\). The first branch of (A3) is therefore precisely the joint measure obtained by averaging \((\mu_v)_{\rm ac}\) over \(v\). Subtracting from \(\Theta\) identifies the second branch with the joint measure obtained from \((\mu_v)_{\rm s}\). This step uses the fibrewise Lebesgue decomposition, since a projection of a singular joint measure can be absolutely continuous.

For the pure point component one has, at \textbf{every} \(E\) and \(v\),

\[
\mu_v(\{E\})=\lim_{\eta\downarrow0}\eta\operatorname{Im}g_v(E+i\eta).
\]

This is bounded convergence for the scalar spectral integral. If \(D=\infty\), (A2) gives \(\eta|g_v|\le1/D_\eta\to0\). If \(D<\infty\), then \(p(E)=E+\int (x-E)^{-1}d\rho(x)\) is real and finite by Cauchy--Schwarz, and

\[
\begin{gathered}
\frac{p(E+i\eta)-p(E)}{i\eta}\\
=1+\int\frac{d\rho(x)}{(x-E-i\eta)(x-E)}
\longrightarrow D(E).
\end{gathered}
\]

The integrable majorant for the integrand is \((x-E)^{-2}\). Thus \(\mu_v(\{E\})=1/D(E)\) when \(v=p(E)\) and is zero otherwise. For each \(v\) the atoms form a countable set and restricting \(\mu_v\) to that set gives exactly \((\mu_v)_{\rm pp}\). The countable set is a section of the Borel graph \(\{(v,E):D(E)<\infty,\ v=p(E)\}\). Restricting (A3) to this graph selects the real branch with \(D<\infty\). Its complement within the real branch gives the singular continuous component. This is the rank-one eigenvalue test, also discussed by Aizenman and Warzel \cite[Sec.~2]{AW15}.

Average over the deleted-site environment, with expectation \(\mathbb E^{(0)}\). Fubini's theorem yields

\begin{equation}
\begin{gathered}
n_{\rm s}(E)=(2\lambda)^{-1}\mathbb E^{(0)}
                  [1_{\{q=0,\ |u|<\lambda\}}],\\
n_{\rm pp}(E)=(2\lambda)^{-1}\mathbb E^{(0)}
                  [1_{\{D<\infty,\ |u|<\lambda\}}],\\
n_{\rm sc}(E)=(2\lambda)^{-1}\mathbb E^{(0)}
                  [1_{\{q=0,\ D=\infty,\ |u|<\lambda\}}].
\end{gathered}
\tag{A4}
\end{equation}

The total density is bounded by \((2\lambda)^{-1}\) by (A3). This proof needs no zero-one law.

\subsection{Changing the distinguished site}

Disintegrate the joint measures as
\[
P(dV)\mu_x^V(dE)=n(E)dE\,Q^x_E(dV).
\]
Translation gives the same \(n\) at all sites. Discard energies with \(n(E)=0\) for these probability kernels only. We write \(Q=Q^0_E\). The symbol \(T_x\) means \((T_xV)_j=V_{x+j}\). The identity of measures in \S 2 holds with arbitrary bounded Borel tests on the off-root environment by Fubini. Since \(m=(V_0-p)^{-1}\) almost surely at an eligible fixed energy, \(q>0\) coincides with \(\Im m>0\). Thus \S 1 and \S 2 give a deterministic partition modulo the discarded energy set. On the positive branch
\[
\begin{gathered}
Q^x_E(dV)=\frac{Y_x(V)}{\pi n(E)} P(dV),\\
Y_x=\Im G_{xx}(E+i0)>0,\quad J_x=\frac{dQ^x_E}{dQ}=\frac{Y_x}{Y_0}.
\end{gathered}
\]
These formulas hold for \(n(E)dE\)-almost every energy of the positive branch. This is exactly the absolutely continuous part by \S 2. The real branch carries the singular part. Set \(\psi_0=1\) on that branch.

Delete site 0, writing \(A\) for the remaining operator and \(b\) for the coupling column. With the notation of \S 2 put \(a=E+\langle b,(A-E-i0)^{-1}b\rangle\). On this branch \(a\) is real. Equation (A3) of \S 2 with arbitrary bounded tests on the deleted environment gives
\begin{equation}
Q(dV)=\frac{1_{\{|a|<\lambda\}}}{2\lambda n(E)}
       P_{\widehat 0}(dV_{\widehat 0})\delta_a(dV_0).
\tag{A5}
\end{equation}
Here \(P_{\widehat 0}\) is the product law away from 0. The normalized column is \(\psi_{\widehat 0}=-(A-E-i0)^{-1}b\) entrywise. Each row of the equation for \(\psi\) follows by taking the limit in a finite sum and using \(V_0=a\) in the root row. This use of a deleted resolvent is justified by the bounded density of the off-root law in (A5). The full resolvent is not evaluated at a Palm sample.

For \(x\ne0\) the Schur complement on \(0,x\), given the remaining potentials, has the form
\[
\begin{pmatrix} V_0-a_0&c\\c&V_x-a_x\end{pmatrix}.
\]
The real coefficient \(c\) is nonzero almost surely since the full \(G_{0x}\) is nonzero almost surely. Formula (A5) on this slice integrates \(dV_x/((2\lambda)^2 n(E))\) on the graph \(V_0=a_0+c^2/(V_x-a_x)\) inside the support square. Interchanging the sites gives the measure with \(dV_0\) in place of \(dV_x\). The absolute Jacobian is \(c^2/(V_x-a_x)^2\), equal to \(|\psi_x|^2\) by the deleted-site equation. Thus \(J_x=dQ^x_E/dQ=|\psi_x|^2\). This proves equivalence, strict positivity of \(J_x\), and also that \(Q\{J_x=1\}=0\) for \(x\ne0\).

Translation covariance gives \(Q_E^x=(T_{-x})_*Q\), hence for bounded measurable \(f\),
\begin{equation}
\begin{gathered}
\int J_x f(T_xV)\,dQ=\int f\,dQ,\\
J_{x+y}(V)=J_x(V)J_y(T_xV).
\end{gathered}
\tag{A6}
\end{equation}
The cocycle identity follows by applying the change of variables twice. All countably many identities may be imposed on a common invariant conull set. In particular
\begin{equation}
\fitmath{24}{h(x)=\mathbb E_Q\min(1,J_x)
     =Q\{J_x\ge1\}+Q\{J_{-x}>1\}.}
\tag{A7}
\end{equation}

Write \(D=1+\int (t-E)^{-2}d\mu_b^A(t)\), where \(\mu_b^A\) is the spectral measure of \(b\) for \(A\). The event \(D<\infty\) gives an \(\ell^2\) column by the spectral theorem. Conversely, if that column is in \(\ell^2\), the equation \((A-E)\psi_{\widehat 0}=-b\) implies \(D<\infty\) by the same theorem. Thus \(\sum_x J_x<\infty\) precisely when \(D<\infty\). Section 2 identifies the latter event under \(Q\) with the pure point component and its complement with the singular continuous component. In particular their probabilities are \(n_{\rm pp}(E)/n(E)\) and \(n_{\rm sc}(E)/n(E)\), respectively.

In fact \(\sum_x J_x=D\) on the real branch. When \(D<\infty\), the deleted resolvent column converges in norm by dominated convergence in the spectral integral and the formula for its norm gives equality. All energies in the null exceptional sets of these disintegrations can be removed simultaneously for all sites.

For completeness, the signed normalization transforms as
\(\psi_j(T_x V)=\psi_{x+j}(V)/\psi_x(V)\). Retain \(0,x,x+j\), omitting repeated sites, and eliminate the exterior. Under \(Q\), deletion of 0 from the finite Schur matrix leaves an invertible block almost surely by (A5) and the full monomial in its determinant. By equivalence with \(Q_E^x\) the same holds for deletion of \(x\). The common finite matrix has a one-dimensional kernel. Normalizing at 0 or at \(x\) gives the claimed identity. Its coordinates are nonzero by the two-site calculation. All site potentials are interior almost surely under \(Q\), including the distinguished site by (A5). Under the ordinary off-root law nonvanishing of each deleted column amplitude follows from the ratio \(G_{0j}/G_{00}\) at an ordinary sample.

\subsection{A polynomial bound used in Appendix~\ref{app:p3-returns}}

For \(0<s<1\), uniform \(v\) on the support interval, and complex constants \(a,b\),
\[
\mathbb E|av+b|^{-s}\le C_{s,\lambda}\max(|a|,|b|)^{-s}.
\]
When \(|b|>2\lambda |a|\) use the lower bound \(|b|/2\) and comparability of \(|b|\) to the maximum up to \(\lambda\)-dependent constants. Otherwise factor out \(a\) and integrate the inverse power of the distance to the real part of the root. Exclude the identically zero polynomial. For a multiaffine polynomial of \(m\) independent variables, successively retain the slope or the intercept according to the presence of each variable in one monomial with largest coefficient. Fubini gives \(C_{s,\lambda}^m\) times the inverse \(s\)-power of that coefficient. Nonzero polynomials have Lebesgue-null zero sets by elementary one-variable induction.
\section{Metric, Trees, Unbounded Returns, and Spatial Averages}\label{app:p3-returns}

\subsection{Statement}

Fix the cubic model of Section~\ref{sec:p3-arch}, with \(\lambda>0\) fixed and \(E\) in the open spectrum at a typical real-branch energy as in Appendix~\ref{app:p3-basis} \S 3. We use all finite deletions on the common set of eligible energies. In particular \(G_{ij}^{(0)}\) below denotes the real entrywise limit of the resolvent on the graph with the origin removed. Put
\[
\psi_0=1,\qquad \psi_{\widehat 0}=-G^{(0)}b ,
\]
where \(b\) equals \(-1\) on the six neighbours of 0 and vanishes elsewhere. This starts as a function of the ordinary iid potentials off 0. All coordinates are nonzero almost surely by the nonvanishing boundary entries in Appendix~\ref{app:p3-basis} \S 1 and the root Schur formula. Under the spectral law \(Q\) of Appendix~\ref{app:p3-basis} the root value is filled by (A5), and the vector solves the equation also at the root. That law has a bounded density relative to the product law \textbf{on the off-root coordinates}. No full inverse at a spectrally selected configuration is used.

For a configuration under \(Q\) let
\[
\begin{gathered}
b_i=\min(1,\lambda-|V_i|),\qquad
 r_i=\frac{|\psi_i|}{\max_{j:\,|j-i|_1\le1}|\psi_j|},\\
l_i=b_i r_i,\qquad
 d_{ij}=\min(l_i,l_j)\quad(i\sim j).
\end{gathered}
\]

\textbf{Proposition.} With \(Q\)-probability one every infinite self-avoiding nearest-neighbour path has infinite sum of \(d_{ij}\). Therefore balls of finite radius in the shortest-path metric of these edge lengths are finite. Every \(l_i\) is strictly positive by the site marginals and normalization.

The challenge is that small amplitude ratios on a fixed path are not independent. The proof is a simultaneous change of variables in the potentials of well separated neighbours. Constants below can depend on \(\lambda,E\) and the fixed degree of the graph. They will not depend on the positions or number of the pairs.

\subsection{An inverse moment of a separated minor}

Take \(k\ge1\) ordered pairs \(y_i,z_i\) of nearest neighbours, all endpoints at distance at least 4 from the origin. Suppose distinct pairs have mutual distance at least 5 in the graph distance. Use \(Y=(y_1,\ldots,y_k)\), \(Z=(z_1,\ldots,z_k)\). For \(0<s<1\),
\begin{equation}
\mathbb E_{P_{\widehat 0}}
      \big|\det G^{(0)}_{Y,Z}\big|^{-s}\le C_s^k .
\tag{D1}
\end{equation}
To prove this, retain \(Y,Z\) and their one-site outer layer \(W\) in the deleted lattice, using the real Schur complement. The size \(m\) of \(W\) is at most \(12k\). All exterior corrections affect only \(W\). The effective matrix \(K\) is real symmetric with cross block \(-I\) from \(Y\) to \(Z\). Write \(K_{WW}=A+\operatorname{diag}V_W\), where \(A\) is real symmetric and independent of the retained variables. The rest of \(K\) has operator norm bounded by a constant independent of \(k\), from the degree bound and bounded potentials. Jacobi's identity for a complementary minor gives in absolute value
\[
|\det G^{(0)}_{Y,Z}|=
 \frac{|\det K_{Y\cup W,Z\cup W}|}{|\det K|}.
\]
The numerator is the absolute determinant of \(A+F+\operatorname{diag}V_W\), where \(F\) is a real matrix of bounded norm, possibly nonsymmetric. This follows by eliminating the \(-I\) block in that minor. None of \(A,F\) depends on \(V_W\).

Let \(P(w)=\det(A+F+\operatorname{diag}w)\), and let \(\|P\|_c\) be its maximum coefficient modulus. Choose a constant \(t>2\|F\|+2\), uniformly in the geometry. Since \(\|(A+itI)^{-1}\|\le1/t\), we have
\[
(1+t)^m\|P\|_c\ \ge\ |P(it\mathbf1)|\ \ge\
       2^{-m}|\det(A+itI)|.
\]
Also \(|\det K|\le C^k|\det(A+itI)|\). For example start with the block diagonal matrix with \(itI\) on \(Y\cup Z\) and \(A+itI\) on \(W\). Its inverse has norm at most \(1/t\), and the difference from \(K\) has bounded norm. Factor the determinant and bound the second factor by the operator norm to power \(2k+m\). Thus \(|\det K|\le C_1^k\|P\|_c\). The full monomial of \(P\) has coefficient one. Integrating the affine inverse moment successively in its \(m\) variables, retaining a maximal coefficient at each step as in Appendix~\ref{app:p3-basis} \S 4, costs at most \(C_s^m\|P\|_c^{-s}\). This proves (D1), including almost sure nonsingularity. The elimination uses finitely many sites at each \(k\), so no limiting determinant of an infinite matrix is needed.

\subsection{Simultaneous small ratios}

For each \(A_0>0\) there is \(C_{A_0}<\infty\) such that, for every family as in \S 2 and every \(0<\epsilon<1\),
\begin{equation}
P_{\widehat0}\{|\psi_{y_i}|\le\epsilon|\psi_{z_i}|
                    \text{ for all }i\}
        \le e^{-A_0 k}+(C_{A_0} k\epsilon)^k.
\tag{D2}
\end{equation}

Condition on the off-root potentials outside \(Z\). Let \(v=V_Z\) and \(X=\psi_Z\). Eliminate the rest of the deleted system. By linearity of the equation with the fixed source \(-b\), there are a real symmetric matrix \(A\), real vectors \(a,h\) and a real matrix \(C\), independent of \(v\), for which
\[
\begin{gathered}
M=\operatorname{diag}v-A,\quad X=M^{-1}a,\\
\psi_Y=h+CX,\qquad G^{(0)}_{Y,Z}=C M^{-1}.
\end{gathered}
\]
These formulas follow first at positive height and then entrywise by the deleted boundary values and Schur inversion. In particular \(C\) is almost surely nonsingular by (D1). Wherever all \(X_i\ne0\) and \(M\) is nonsingular, the map \(v\mapsto X\) is one-to-one, since \(v_i=(a_i+(AX)_i)/X_i\). Its derivative is \(-M^{-1}\operatorname{diag}X\), so
\[
dv=\frac{|\det M|}{\prod_i|X_i|}\,dX .
\]

Two exceptional sets will be discarded. First discard \(|\det M|/|\det C|>e^{Lk}\). By (D1) with \(s=1/2\) its unconditional probability is bounded by \(C^k e^{-Lk/2}\). Second, by Cramer's rule \(X_i=P_i(v)/P(v)\), where \(P_i,P\) are multiaffine. They are nonzero polynomials for almost every conditioning by Fubini. Define \(a_i^*=\|P_i\|_c/\|P\|_c>0\). Conditional on the fixed data,
\[
\mathbb E_v\left[(|X_i|/a_i^*)^{1/2}
              +(a_i^*/|X_i|)^{1/2}\right]\le C^k.
\]
The upper bounds for polynomial values cost at most \((1+\lambda)^k\) times the coefficient norm. The inverse moments again cost a fixed factor per coordinate. Thus the probability of any \(|\log(|X_i|/a_i^*)|>Lk\) is at most \(k C^k e^{-Lk/2}\). Take \(L\) large enough to bound the total discarded probability by \(e^{-A_0 k}\). The first exceptional set was controlled before conditioning on any successful ratio event.

For each coordinate the remaining sizes are covered by at most \(C_L k\) dyadic intervals \([b_i',2b_i']\) for the absolute value. On the product of one such choice the ratio event implies \(|(h+CX)_i|\le 2\epsilon b_i'\). This latter parallelepiped has volume \((4\epsilon)^k\prod b_i'/|\det C|\). On the retained set the inverse Jacobian is at most \(e^{Lk}|\det C|/\prod b_i'\). Multiply, include the density \((2\lambda)^{-k}\), and sum over intervals. This proves (D2). The crude number of intervals is precisely why the factor \(k\) is present.

\subsection{Excluding a finite-length path}

Fix a starting site \(o\). There are at most \(6^n\) self-avoiding paths of \(n\) steps from it. Because the vertices of each path are distinct, the ordinary iid probability of having at least \(n/16\) vertices away from 0 with \(b_i<b_*\) is at most \(2^{n+1}(b_*/\lambda)^{n/16}\) for any \(0<b_*<\min(1,\lambda)\). Take \(b_*\) sufficiently small for the bound to be summable after the path count. The estimate transfers to \(Q\) by the bounded off-root density.

Suppose such a path has total length at most \(\delta>0\) and is outside this exceptional event. At least \(n/2\) edges have length at most \(2\delta/n\), hence at least \(n/4\) distinct vertices have \(l_i\le2\delta/n\), since a vertex of the path belongs to at most two path edges. Excluding the vertices of small margin and a fixed ball around the physical root still leaves at least \(n/8\) vertices for all sufficiently large \(n\). At each remaining vertex \(y\) some neighbour \(z\) satisfies
\[
|\psi_y|\le (2\delta/(n b_*))|\psi_z|.
\]
Here choose \(n\) large so the ratio is less than one. By greedily deleting a bounded graph ball after each selection, choose \(k=\lfloor c n\rfloor\) pairs with the separation in \S 2 for a fixed \(c>0\). The number of possible lists on each path, in path order, is at most \(2^{n+1}6^n\). Apply (D2) with \(\epsilon=2\delta/(n b_*)\). First take \(A_0\) large compared to \(1/c\), then \(\delta\) small enough depending only on \(A_0,c,b_*\) and the constants in (D2). The union bound over paths and lists is summable in \(n\). Again only one constant factor is needed for the passage to \(Q\).

Borel--Cantelli and countability of the starting site show that for every \(o\), almost surely no arbitrarily long self-avoiding paths of total length at most this same \(\delta\) start at \(o\). A putative infinite path of finite length would admit a tail with that bound, a contradiction. Finally if a metric ball were infinite, paths of uniformly bounded length to its vertices could be chosen self-avoiding. Finite branching and a diagonal subsequence of prefixes would give an infinite path of bounded total length. This proves the proposition.
\subsection{Finite-Volume Tree Coordinate Change}

For a finite real symmetric matrix of the form below, put
\[
P_c(z)=\sum_{T}\prod_{\{i,j\}\in T}c_{ij}z_i z_j ,
\]
where \(T\) runs over spanning trees of the marked sites. The distinguished site has index 1 in this calculation, corresponding to site 0 of the lattice in Appendix~\ref{app:p3-basis}. For a singleton take the empty product to be one.

Consider a real symmetric matrix on \(m\) marked coordinates with entries \(V_i-a_i\) on the diagonal and \(-c_{ij}\) off it. At a zero with kernel vector \(z\), \(z_1=1\), \(z_i\ne0\), one must have
\begin{equation}
V_i=a_i+\sum_{j\ne i}c_{ij}z_j/z_i.
\tag{M3}
\end{equation}
Give \(V_2,\ldots,V_m\) the ordinary real product Lebesgue measure, setting \(V_1\) by the zero equation and keeping only assignments inside the potential intervals. Write \(K\) for this matrix and \(L=\mathrm{diag}(z)K\mathrm{diag}(z)\). The latter has zero row sums and off-diagonal entries \(-c_{ij}z_i z_j\). Its minor deleting 1 equals \(P_c(z)\). Indeed orient the complete graph arbitrarily, form its incidence matrix with the first row removed, multiply by the diagonal of edge weights and then the transposed incidence matrix. Cauchy--Binet gives the formula since a tree incidence minor has determinant of modulus one by deleting leaves, while a cycle gives dependent columns.

The derivative of (M3) away from the first coordinate is the matrix \(-\mathrm{diag}(z_i^{-1})_{i>1}K^{(1)}\), where \((1)\) means deletion of 1. Thus
\begin{equation}
\left|\det\frac{\partial(V_2,\ldots,V_m)}
                  {\partial(z_2,\ldots,z_m)}\right|
        = |P_c(z)|\prod_{i>1}|z_i|^{-3}.
\tag{M4}
\end{equation}
Where this determinant is nonzero, (M3) is injective in the nonroot coordinates. In fact the rows other than 1 uniquely solve for \(z_2,\ldots,z_m\). Apply the change of variables on this regular set. The omitted set has zero integral in (M4), and the images with singular \(K^{(1)}\) have zero volume in the free potentials by the full diagonal monomial. For a disconnected array the tree product vanishes and no positive measure claim is made. Formula (M4) is a volume computation at a fixed energy with one potential tuned. Sampling a random eigenvalue without the root weight would require a separate calculation.
\subsection{Unbounded Returns on the Singular Continuous Component}

\subsubsection{A consequence of the proper metric}

Use the real spectral Palm law \(Q=Q_E^0\) and normalized real solution \(\psi_0=1\) of Appendix~\ref{app:p3-basis} \S 3. Write \(J_x=|\psi_x|^2\), so that \(dQ^x/dQ=J_x\). On a common conull set all \(\psi_i\ne0\), all potentials lie strictly inside their intervals, and the solution at \(T_xV\) is \(\psi_{x+\cdot}/\psi_x\). The last identity follows from the common two-site Schur graph and normalization, or by eliminating down to any finite set containing \(0,x\) and the queried site. Let \(S=\{\sum_x J_x=\infty\}\), the singular continuous component at this energy.

Use the following metric on \(S\). Give each nearest-neighbor edge \(ij\) length
\[
\begin{gathered}
d_{ij}=\min(\ell_i,\ell_j),\\
\ell_i=\min(1,\lambda-|V_i|)\min\left(1,\frac{|\psi_i|}{\max_{j\sim i}|\psi_j|}\right).
\end{gathered}
\]
Its bounded balls are finite \(Q\)-almost surely on \(S\), by Appendix~\ref{app:p3-returns}. In a locally finite graph with strictly positive edge lengths this is equivalent to absence of an infinite simple path of finite length. Indeed an infinite bounded ball would give simple paths with a common length bound and arbitrarily many edges. Finite branching then gives an infinite such path.

\textbf{Conclusion.} Fix any countable collection of Borel tests of finitely many coordinates \((V_j,\psi_j)\) in the rooted normalization. For almost every \(V\in S\), simultaneously for all sites \(i\), each test \(A\) passed at \(T_i V\), and each open interval \(I\subset(0,\infty)\), there are infinitely many sites \(y\) with
\begin{equation}
T_y V\in A,\qquad
 |\psi_y|/|\psi_i|\in I.
\tag{C1}
\end{equation}
In particular, on the singular continuous component the amplitudes are unbounded even on the occurrences of any given local pattern present in the sample. For any site \(i\) and any \(h>0\), there exist \(y_n\to\infty\) with \(|\psi_{y_n}|/|\psi_i|\to h\), and for every fixed \(j\),
\[
V_{y_n+j}\to V_{i+j},\qquad
 \psi_{y_n+j}/\psi_{y_n}\to\psi_{i+j}/\psi_i .
\]
Use the countable basis of rational open cylinders to obtain the last assertion. The signs of the relative coordinates are included. The sign of \(\psi_{y_n}/\psi_i\) is unspecified.

\subsubsection{Restricted recurrence}

For any measurable event \(A\) and \(0<\delta<1\), almost every \(V\in A\cap S\) has infinitely many \(y\) with
\begin{equation}
T_yV\in A,\qquad \delta\le J_y(V)\le1/\delta .
\tag{C2}
\end{equation}
Here is a direct proof. Let \(A_M\subset A\) be those points having at most \(M\) such visits to \(A\). From \(V\in A_M\), in each band \(\delta^{j+1}<J_y\le\delta^j\), \(j\ge0\), at most \(M\) returns to \(A_M\) are possible. Viewed from any of these return sites, all their relative weights are comparable by the cocycle, and they all belong to \(A\). Summing over bands bounds the total weight of returns of weight at most one by \(M/(1-\delta)\). The identity \(\int J_x f(T_xV)\,dQ=\int f\,dQ\) then gives
\[
\begin{gathered}
\int_{A_M}\sum_y 1_{A_M}(T_yV)1_{\{J_y>1\}}\,dQ\\
=\int_{A_M}\sum_y 1_{A_M}(T_yV)J_y1_{\{J_y<1\}}\,dQ
 \le M/(1-\delta).
\end{gathered}
\]
Thus the total weight of all returns to \(A_M\) is finite there almost surely. On every such orbit select the return of largest weight, breaking ties lexicographically. The selection is measurable and translation covariant by the cocycle, after removing an invariant null exceptional set. For the set \(B\) of points in \(A_M\) at which 0 is selected, its translates are disjoint and cover \(A_M\) up to null sets. Hence \(\int_B\sum_yJ_y\,dQ=\sum_yQ(T_y B)\le1\). Invariance of \(S\) proves \(Q(A_M\cap S)=0\). Taking the union over \(M\) proves (C2).

\subsubsection{Compact changes of amplitude}

Fix a finitely supported real function \(g\) on sites. Define
\begin{equation}
\begin{gathered}
\psi'_i=e^{g_i-g_0}\psi_i,\\
V'_i=V_i+\sum_{j\sim i}(e^{g_j-g_i}-1)\psi_j/\psi_i .
\end{gathered}
\tag{C3}
\end{equation}
On the subset where all changed potentials stay in the open support, the pushforward of the restricted \(Q\) under \(V\mapsto V'\) is absolutely continuous with respect to \(Q\), and the normalized Palm solution there is exactly \(\psi'\) almost surely. We justify both facts, since merely checking the difference equation would not identify the Palm solution.

Take a finite set \(X\) containing 0, the support of \(g\), and every neighbor of that support. Condition on the exterior. The real Schur complement on \(X\) is of the form in Appendix~\ref{app:p3-returns} (M3), with exterior corrections supported on the sites adjacent to \(X^c\). Such sites have \(g_i=0\). Write \(z=\psi|_X\) and use 0 as the normalization coordinate. By the root graph formula (A5), the conditional unnormalized measure is a constant times ordinary volume in the nonroot potentials, restricted to admissible root values. Consequently in \(z_{X\setminus\{0\}}\) coordinates it has density proportional to
\[
1_{\rm admissible}\,|P_c(z)|\prod_{i\in X\setminus\{0\}}|z_i|^{-3}.
\]
The regular chart and injectivity are those of (M3)--(M4). For almost every exterior with positive mass, \(P_c\) is a nonzero polynomial, since the root-deleted matrix is invertible for almost all nonroot potentials, and the normalized null vector has no zero coordinates. The map \(z_i\mapsto e^{g_i-g_0}z_i\) is nonsingular and linear on these free coordinates. The target exceptional algebraic sets therefore have zero source mass as well. On the admissible regular target the density is strictly positive, proving the asserted absolute continuity. If \(X=\{0\}\) and \(g=0\), the assertion is immediate.

The potentials given by (M3) after this scaling are precisely (C3), because both indices of every exterior correction scale by the same factor. The exterior solution for the Palm column is the deleted exterior resolvent at the chosen boundary value applied to the boundary forcing, with the sign from the Schur formula. This identity follows from eliminating the exterior in the root-deleted equation first at positive imaginary part and passing entrywise to the boundary on the regular chart. All boundary inputs scale by \(e^{-g_0}\), so all exterior entries have exactly this same factor. This verifies the claimed normalized solution, and in particular (C3) preserves membership in \(S\).

If \(|g_i-g_j|\le c\,d_{ij}\) on every edge, then
\[
|V'_i-V_i|\le 6ce^c\,\min(1,\lambda-|V_i|).
\]
Choose \(c>0\) with \(6ce^c<1\). The open support condition then holds automatically.

\subsubsection{Proof of (C1)}

Work first at \(i=0\). Let \(A\) be a test passed at 0 and let \(K\) contain all its coordinate sites, their neighbors and 0. Fix a rational nonzero \(b\) and choose \(0<c'<c\). The function
\[
g_i^*=\operatorname{sgn}(b)\big(|b|-c'\operatorname{dist}_d(i,K)\big)_+
\]
has finite support by the finiteness of metric balls and equals \(b\) on \(K\). Its edge differences are bounded by \(c'd_{ij}\). Retain the exact value \(b\) on \(K\), keep all zeros, and approximate its remaining finitely many nonzero values by rationals sufficiently accurately to satisfy the edge bounds with constant \(c\). This is possible because only finitely many incident edges are relevant and all lengths are positive. Use \(g=0\) for \(b=0\).

All these rational choices belong to a single countable family of deterministic compact functions. Thus (C2) on the modified samples, for the given countable tests and a countable sequence \(\delta\uparrow1\), holds simultaneously for every admissible choice at almost every original sample, by \S 6(c). No nonsingularity for a general sample-dependent map is required.

At the modified root the test \(A\) is unchanged because the normalized amplitudes and the potentials on its test coordinates agree exactly. At sufficiently distant \(y\), the same test at \(T_yV'\) agrees with that at \(T_yV\), since all the local amplitudes scale by the same factor and the local potentials are unchanged. But \(J_y(V')=e^{-2b}J_y(V)\) there. Restricted recurrence (C2) in \(V'\) gives infinitely many visits to \(A\) in \(V\) with
\[
e^b\sqrt\delta\le|\psi_y|\le e^b/\sqrt\delta.
\]
Rational \(b\) and the sequence \(\delta\uparrow1\) fit inside any prescribed \(I\). Nonsingularity under each shift and countability of sites prove (C1) at all \(i\).
\subsection{Ergodic and Spatial Averages}

\subsubsection{Averages for stationary laws}

Let a measure-preserving action \(S_x\) of \(\mathbb Z^d\) act on a sigma-finite measure space with measure \(M\). Let \(D_R\) denote the centered integer cubes. For \(f\in L^1(M)\), the averages of \(|f|\) satisfy
\[
M\left\{\sup_R |D_R|^{-1}\sum_{x\in D_R}|f|\circ S_x>u\right\}
 \le 3^d\|f\|_1/u .
\]
Indeed truncate to \(R\le N\). At a given sample consider all violating centers in \(D_L\) and choose disjoint witnessing cubes greedily in order of decreasing radius. The triple dilates cover all violating centers, and each has size at most \(3^d\) times the original size. Thus the count of such centers is at most \(3^d/u\) times the sum of \(|f|\circ S_x\) over \(D_{L+N}\). Integrate by invariance, divide by \(|D_L|\), send \(L\to\infty\), then \(N\to\infty\). In dimension one this also bounds one-sided averages with a further factor of two by domination.

For probability laws these averages of \(f\) converge almost surely to its conditional expectation on the invariant sigma field. To see this, first take bounded invariant functions and finite sums of differences of bounded functions with their unit translates. On these the conclusion follows by counting boundary terms, and by invariance of the integral over any invariant event. This span is dense in \(L^2\), since every vector orthogonal to all such differences is invariant and orthogonality to all bounded invariants then forces zero. It is therefore dense in \(L^1\) as well. Approximate with errors \(2^{-2j}\) in \(L^1\). The maximal bound and Markov's inequality for the conditional expectations make both errors eventually at most \(2^{-j}\) almost surely. This proves convergence. The argument applies to a single directional shift and one-sided intervals as well. For the iid lattice the full action and every shift by a nonzero vector are ergodic by independence of distant translates of cylinder events and approximation in probability.

\subsubsection{All positive thresholds on the singular branch}

Fix a typical energy on the real branch of Appendix~\ref{app:p3-basis} with \(n(E)>0\). Use \(Q=Q^0_E\), \(J_x=|\psi_x|^2\), and write \(N_b(R)=\#\{x\in D_R:J_x>b\}\). The root graph (A5) shows \(Q\perp P\). Approximate its supporting graph by finite-coordinate sets \(C_k\) with \(P(C_k)+Q(C_k^c)<2^{-k}\). This follows from approximation of Borel sets by the generating algebra for the finite measure \(P+Q\).

For each fixed \(k\) the spatial frequency of \(1_{C_k}(T_xV)\) converges to \(P(C_k)\) under \(Q\). It does so under \(P\) by \S 7(a). Changing the root affects only finitely many translates of a finite-coordinate event. Fubini and the bounded off-root density in (A5) therefore transfer this convergence to \(Q\).

On the common invariant full-measure set of (A6) consider the transformations
\[
\widetilde T_x(V,t)=(T_xV,t-\log J_x(V)),\qquad
 d\widetilde Q=dQ\,e^t dt .
\]
They form an action preserving \(\widetilde Q\) by (A6), since substituting \(t'=t-\log J_x\) contributes \(J_x\). For any \(b>0\) and any measurable event \(A\) in the base, define \(B=A\times(-\infty,1-\log b]\), of measure \(eQ(A)/b\). Whenever \(T_xV\in A\) and \(J_x>b\), every initial \(t\in[0,1]\) gives a visit to \(B\). Apply \S 7(a) to obtain
\begin{equation}
\begin{gathered}
Q\left\{\sup_R\frac{1}{|D_R|}\sum_{x\in D_R}
  1_A(T_x V)1_{\{J_x>b\}}>u\right\}\\
\le \frac{27e}{e-1}\frac{Q(A)}{bu}.
\end{gathered}
\tag{F1}
\end{equation}
Take \(A=C_k^c\). Borel--Cantelli for a countable sequence \(u\downarrow0\) shows that this supremum of frequencies converges to zero as \(k\to\infty\). The remaining visits are bounded by the frequency of \(C_k\). Hence \(N_b(R)/|D_R|\to0\), first for positive rational \(b\), then simultaneously for all \(b>0\) by monotonicity. The empirical distribution of \(J_x\) converges weakly on \([0,\infty)\) to \(\delta_0\).

\subsubsection{Fractional powers}

Set \(A\) equal to the entire base in (F1) and take \(b=2^j,\ u=2^{-j\beta}\) with \(0<\beta<1\). The exceptional probabilities are summable for \(j\ge1\). For almost every sample and all large \(j\) the frequency is therefore bounded by \(2^{-j\beta}\) simultaneously in \(R\). For \(0<p<\beta\) this controls the contribution of \(J_x>2^k\) to the average of \(J_x^p\) by
\[
\sum_{j\ge k}2^{(j+1)p-j\beta}
\]
for large \(k\). The bounded truncations tend to zero by \S 7(b). Use a countable sequence \(\beta\uparrow1\). This proves almost sure convergence to zero for all \(0<p<1\) at once. This argument gives no first-moment uniform integrability on the singular branch.

On the positive branch \(Y_x=\Im G_{xx}(E+i0)\) is a stationary factor in the original iid law. At a typical such energy \(\mathbb E_P Y_0=\pi n(E)\in(0,\infty)\). Apply \S 7(a) to \(Y_0\), its positive integer tail truncations \(Y_0 1_{\{Y_0>k\}}\), and indicators of rational half-lines. This gives convergence of the empirical law together with uniform integrability along the averages. Hence on a single full-measure event all powers \(0<p\le1\) have their ordinary expectations as limits before dividing by \(Y_0^p\), since \(y^p\le y\) above one. The same event holds under \(Q\) by Appendix~\ref{app:p3-basis} \S 3. In particular the limit after division is strictly positive.


\begin{thebibliography}{99}

\bibitem{GT97} F.~Gesztesy and E.~Tsekanovskii, \emph{On matrix-valued Herglotz functions}, Math.~Nachr.~\textbf{218} (2000), 61--138; \href{https://arxiv.org/abs/funct-an/9712004}{arXiv:funct-an/9712004}.
\bibitem{Zer98} M.~P.~W.~Zerner, \emph{Directional decay of the Green's function for a random nonnegative potential on $\mathbb{Z}^d$}, Ann.~Appl.~Probab.~\textbf{8} (1998), 246--280.
\bibitem{ASFH00} M.~Aizenman, J.~H.~Schenker, R.~M.~Friedrich, and D.~Hundertmark, \emph{Finite-volume fractional-moment criteria for Anderson localization}, Comm.~Math.~Phys.~\textbf{224} (2001), 219--253; \href{https://arxiv.org/abs/math-ph/9910022}{arXiv:math-ph/9910022}.

\bibitem{AW15} M.~Aizenman and S.~Warzel, \emph{Boosted Simon--Wolff spectral criterion and resonant delocalization}, preprint (2015), \href{https://arxiv.org/abs/1412.3681}{arXiv:1412.3681}.

\bibitem{JL00} V.~Jak\v{s}i\'c and Y.~Last, \emph{Spectral structure of Anderson type Hamiltonians}, Invent.~Math.~\textbf{141} (2000), 561--577.
\bibitem{SW86} B.~Simon and T.~Wolff, \emph{Singular continuous spectrum under rank one perturbations and localization for random Hamiltonians}, Comm.~Pure Appl.~Math.~\textbf{39} (1986), 75--90.
\bibitem{AM93} M.~Aizenman and S.~Molchanov, \emph{Localization at large disorder and at extreme energies: an elementary derivation}, Comm.~Math.~Phys.~\textbf{157} (1993), 245--278.

\bibitem{Kle08} A.~Klein, \emph{Multiscale analysis and localization of random operators}, preprint (2007), \href{https://arxiv.org/abs/0708.2292}{arXiv:0708.2292}.
\bibitem{SO14} K.~Slevin and T.~Ohtsuki, \emph{Critical exponent for the Anderson transition in the three dimensional orthogonal universality class}, New J.~Phys.~\textbf{16}, 015012 (2014); \href{https://arxiv.org/abs/1307.4483}{arXiv:1307.4483v4}.
\bibitem{Sch15} J.~Schenker, \emph{How large is large? Estimating the critical disorder for the Anderson model}, Lett.~Math.~Phys.~\textbf{105}, 1 (2015); \href{https://arxiv.org/abs/1305.6987}{arXiv:1305.6987}.
\bibitem{Bar26} S.~Barez, \emph{Sharp frequency-averaged Mott order in the localized Anderson model}, HexagonMath 2612.05872v1 (2026).
\bibitem{TorchbearerWen2026} J.~Wen, M.~Liu, and C.-K.~Duan, \emph{Autonomous theoretical research with persistent memory and blinded verification}, Zenodo, v1.1.0, \href{https://doi.org/10.5281/zenodo.25660333}{doi:10.5281/zenodo.25660333} (2026).
\end{thebibliography}
\end{document}